\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathtools,amssymb,newtxtext,newtxmath}
\usepackage[width=153mm,height=236mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{microtype,enumitem}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newtheorem{inputthm}[thm]{Arithmetic input}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\A}{\mathbb A}

\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2em,itemsep=3pt,topsep=5pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.7em,itemsep=3pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\def\ps@articleheads{%
  \let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@oddhead{\small\hfil\textsc{\runningtitle}\hfil\llap{\thepage}}%
  \let\@evenhead\@oddhead}
\makeatother
\newcommand{\runningtitle}{Elekes--R\'onyai expansion over the integers}
\title{Near-quadratic Elekes--R\'onyai expansion\\ over the integers}
\date{December 15, 2026}
\keywords{Polynomial expansion, Elekes--R\'onyai problem, conditional entropy, rational points}
\hypersetup{pdftitle={Near-quadratic Elekes--R\'onyai expansion over the integers}}
\begin{document}
\begin{abstract}
We propose a proof that a bivariate polynomial of degree at most
\(d\) takes \(\gg_{d,\varepsilon} n^{2-\varepsilon}\) values on the product
of any two \(n\)-element sets of integers, unless it has one of the
classical additive or multiplicative forms. More generally, the sets
may lie in a common number field of bounded degree. The arithmetic
input is the uniform Bombieri--Lang covering theorem. Conditioning on
the value of the polynomial produces systems of collision equations
with many solutions. We study the fibers obtained by fixing the
exterior variables of such a system. The main geometric steps are a
classification of low-genus row collisions and the construction of
pluricanonical forms on suitable degenerations of the fibers.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:1}

For a polynomial \(F\in\C[x,y]\) and two finite sets \(A,B\subset\C\), write
\[
             F(A,B)=\{F(a,b):a\in A,\ b\in B\}.
\]
The problem of Elekes and R\'onyai~\cite{ER} asks how small this set can
be when \(A\) and \(B\) both have \(n\) elements. We call \(F\)
\emph{special} if it admits one of the representations
\begin{equation}\label{special}
             F=P\big(U(x)+V(y)\big)
      \qquad\text{or}\qquad
             F=P\big(U(x)V(y)\big),
\end{equation}
where \(P,U,V\) are univariate polynomials over \(\C\). Constants
are allowed. Over the reals, Raz, Sharir and Solymosi~\cite{RSS}
obtained the exponent \(4/3\) outside these two classes. Solymosi and
Zahl~\cite[Corollary~1.5]{SZ} raised it to \(3/2\). For the
near-quadratic conjecture see Makhul, Roche-Newton, Warren and
de Zeeuw~\cite[discussion following Theorem~5]{MRWZ}.
Pohoata~\cite[Theorem~1.1]{Poh} and Liu~\cite[Theorem~1.2]{Liu}
gave counterexamples over \(\mathbb R\) using nonspecial quadratics.

The field of the inputs matters. Solymosi~\cite{Sol} studied the
structure of polynomials with linear-size images over \(\Q\).
Using uniform bounds for rational points on curves, Makhul,
Roche-Newton, Stevens and Warren~\cite[Corollary~5]{MRSW} obtained
conditional expansion estimates for polynomials
\(h(x)+g(x,y)^2\) with suitable squarefree fibers.
Here we keep the degree of the input field bounded and allow arbitrary
complex coefficients.

\begin{thm}\label{main}
Fix positive integers \(d,l\) and a real number \(\varepsilon>0\).
Let \(F\in\C[x,y]\) have total degree at most \(d\), and suppose that
neither representation in \eqref{special} holds. Using Arithmetic
input~\ref{input}, one has
\begin{equation}\label{er-bound}
                      |F(A,B)|\gg_{d,l,\varepsilon}n^{2-\varepsilon}
\end{equation}
for any \(n\)-element subsets \(A,B\) of a common number field
\(K\subset\C\) of degree at most \(l\).
\end{thm}

In particular, the constant for integer sets depends only on \(d\) and
\(\varepsilon\). There are no height restrictions on the inputs or
coefficients. When \(F\) is real, the two alternatives can equivalently
be tested over \(\mathbb R\), as we show below.

The loss of a factor \(n^\varepsilon\) cannot in general be replaced
by a constant. Indeed, for \(F=x(x+y)\) the quotient \(F_x/F_y=2+y/x\)
does not factor into functions of the individual variables, as either
form in \eqref{special} would require. On \(A=B=\{1,\ldots,n\}\)
every value appears in the \(2n\) by \(2n\) multiplication table.
The number of distinct entries in that table is \(o(n^2)\)
by the multiplication table theorem of Erd\H{o}s~\cite{Erdos}. Ford~\cite{Ford}
determined the order of magnitude.

\subsection{The collision argument}
Consider picking a pair uniformly from \(A\times B\), observing its
value under \(F\), and then sampling another pair uniformly from the
same level. The second pair is again uniformly distributed on the
whole product. If the image is small, the second pair retains
substantial conditional entropy even after the first pair has been
specified. Our starting point was the conditional resampling
construction in the Erd\H{o}s--Szemer\'edi proof of Alp\"oge,
Anonymous and Claude~\cite{coupling}. We use their coupling with a
polynomial as the observable. The numerical sum--product bound plays
no role in the deduction.

We apply this operation to overlapping pairs of coordinates.
Each application introduces an equation
\(
 h(L,T)=h(R,B)
\)
for an inner polynomial \(h\) of \(F\). The construction is arranged
so that the number of equations is large compared with the number
of exterior coordinates. The surplus of conditional entropy then
persists after we specify the exterior coordinates. The resulting
configurations escape each fixed proper algebraic exceptional set
with high probability.

Sections~\ref{sec:2} and~\ref{sec:3} show that this is impossible if the
geometric generic fibers over the exterior coordinates are of general
type. The proof of general type splits according to the reduced
quotient \(h_x/h_y\). When both its numerator and denominator have a
factor depending on both variables, alternating critical points yield
a degeneration to power equations in Section~\ref{sec:4}. In the
remaining case, the genus of a curve formed by equating two rows
leaves only two families of polynomials in Section~\ref{sec:5}.
Sections~\ref{sec:6} and~\ref{sec:7} treat their limiting grids.
The common analytic ingredient is an estimate for the mass of a
residue form on complex annuli. It translates into an order of
vanishing along every divisor that dominates the boundary space.
We complete the proof in Section~\ref{sec:8}.

The companion paper~\cite{esComp} uses the same argument for rational
points in families and the same specialization principle
(Sections~7 and~6 there). It replaces the collision network by a chain
of rectangles. Neither main theorem is used to prove the other.

\subsection{Composition and the field of coefficients}
Call \(h\) \emph{indecomposable} if \(h=P(q)\), with \(P\) univariate
and \(q\in\C[x,y]\), implies \(\deg P=1\). By removing successive
nonlinear outer factors we can write a nonspecial \(F\) as \(P(h)\)
with \(h\) indecomposable. Then \(h\) is nonspecial, and
\[
                     |F(A,B)|\ge \frac{|h(A,B)|}{\deg P}.
\]
All degrees in this reduction are bounded by \(\deg F\).

\begin{lem}\label{real}
If a real polynomial admits a representation in \eqref{special} over
\(\C\), it admits one of the same kind over \(\mathbb R\).
\end{lem}
\begin{proof}
The assertion is immediate for a polynomial in at most one variable.
Suppose \(F\) depends on both variables.
Normalize a nonconstant inner polynomial \(q\) in \(F=U(q)\) by making its
constant coefficient zero and a chosen leading monomial coefficient one. Use the
lexicographically leading monomial of the highest homogeneous part. If \(j=\deg
U,\ e=\deg q\), write \(q_i\) for the part of degree \(i\). The coefficient of the
leading monomial of \(F\) is the leading coefficient \(u_j\) of \(U\), hence is
real. From the top form \(u_j q_e^j\), the conjugate of \(q_e\) differs by a
\(j\)-th root of unity, forced to be one by the normalization. Comparing
homogeneous parts of degree \(je-s\) for \(1\le s<e\) determines \(q_{e-s}\)
successively, since the new term is \(ju_j q_e^{j-1}q_{e-s}\) and the lower powers
of \(U\) have degree at most \(je-e\). Thus all \(q_i\) are real. Substitution
into a nonconstant polynomial is injective on the univariate polynomial ring, so
\(U\) is real as well.

Apply this normalization directly to the inner polynomial of a complex exceptional
expression. In the additive case the normalized \(q\) still has no mixed terms,
and equals \(q(x,0)+q(0,y)\). In the multiplicative case \(q+c\) has coefficient
matrix of rank one for some \(c\in\mathbb C\). Since both factors are nonconstant,
a mixed coefficient \(q_{ij}\ne0\) exists, \(i,j>0\), where the subscripts now
denote monomial indices. The minor with rows \(0,i\) and columns \(0,j\) gives
\(c=q_{i0}q_{0j}/q_{ij}\in\mathbb R\). The rank-one real matrix of \(q+c\) factors
into a real column times a real row. This supplies real univariate factors, with
the shift absorbed in the real outer polynomial. Hence the exceptional
alternatives over \(\mathbb C\) and over \(\mathbb R\) coincide for real \(F\).
\end{proof}

\section{Rational points in families}\label{sec:2}

For a complex affine variety \(X\subset\A^a\) and a subfield \(K\subset\C\), write
\(X[K]=X(\C)\cap K^a\). This notation places a restriction on the coordinates of
a point, even when \(X\) has no specified model over \(K\). We use general type in
the birational sense, on a smooth projective model.

\begin{inputthm}[Uniform Bombieri--Lang, {\cite{UBL}}]\label{input}
Fix positive integers \(a,d_0,h\). There is a constant \(B=B(a,d_0,h)\)
with the following property. Let \(X\subset\A^a_\C\) be cut out
set-theoretically by equations of degree at most \(d_0\), and let
\(K\subset\C\) be a number field of degree at most \(h\). There are
irreducible closed subvarieties \(Z_1,\ldots,Z_b\subset X\) such that
\[
                   X[K]\subseteq\bigcup_{j=1}^b Z_j,\qquad b\le B.
\]
Each \(Z_j\) is cut out in \(\A^a\) in degrees at most \(B\).
No positive-dimensional \(Z_j\) is of general type.
\end{inputthm}

This is a consequence of the covering assertion of Alp\"oge, Anonymous
and Claude~\cite{UBL}. In their statement we use
\texttt{UniformPoints.PointBounds.Lang}, the middle conjunct of
\texttt{UniformBombieriLang.Statement}. The verification report
cited there concerns that formal statement. The passage to families
below requires a separate geometric argument.

Take the
algebraically closed field to be \(\C\), the transcendence set to be empty,
and \(\sigma=\max(1,a,d_0,h)\). The bound there is
\(\operatorname{ack}(23,\sigma+1)\). Both \(X\) and the \(Z_j\) may have
arbitrary complex coefficients. Each \(Z_j\) is required to admit no dominant rational map to a
positive-dimensional variety of general type at any finite weight. For this
application it suffices to test the full function field,
using the coordinate functions at the generic point as numerators and
\(1\) as denominator, adjoining zero entries if needed.

For completeness, suppose a smooth projective model \(W\) of an
irreducible variety of dimension \(b'>0\) is of general type. Choose
sections \(s_0,\ldots,s_{b'}\) of \(\omega_W^{\otimes m}\) such that
\(z_i=s_i/s_0\), \(1\le i\le b'\), form a transcendence basis. Let
\(D_i\) be the derivations dual to \(dz_i\) and write
\[
 s_0=g(dz_1\wedge\cdots\wedge dz_{b'})^{\otimes m}.
\]
Every discrete valuation ring of \(\C(W)\) containing \(\C\) has a center
on \(W\) by properness. Choose functions \(u_j\) regular near the center
whose differentials form a local frame. Then
\(g=c\det(D_i u_j)^m\), with \(c\) in the valuation ring. Applying the
same calculation to \(s_i\) gives the corresponding identity for \(gz_i\).
These are the regularity conditions in the cited definition of general
type. Thus a positive-dimensional variety of general type cannot occur
as one of the covering varieties.

\subsection{A fixed exceptional set}
The input allows the \(Z_j\) to vary with the fiber and the number field.
We need a single exceptional set in the total space. The problem of
uniformity in families goes back to Caporaso, Harris and Mazur~\cite{CHM}
and Abramovich and Voloch~\cite[Theorems~1.5--1.6]{AV}.

The geometric principle we need appears in Davidson and Wooley
\cite[Lemma~2.3]{DW}. Subvarieties of bounded degree that have
positive dimension and fail to be of general type cannot sweep out
a projective variety of general type. They use this principle to
deduce a relative bound from weak Bombieri--Lang over \(\Q\)
\cite[Proposition~2.1]{DW} and over a fixed number field
\cite[Proposition~2.2]{DWK}. Here the parameters can be complex,
the geometric generic fiber may have several components, and the
bound is uniform in number fields of bounded degree. We give a
proof using differentials and the bounded equations of the cover.

\begin{lem}\label{moving}
Let \(k\) be algebraically closed of characteristic zero, let \(V/k\)
be an integral variety of general type, and let \(L/k\) be a finitely
generated extension. Suppose that \(Z\subset V_L\) is geometrically
integral of positive dimension and that the composite \(Z\to V_L\to V\)
has dense image. Then \(Z\) is of general type over \(\overline L\).
\end{lem}

\begin{proof}
Write \(b=\dim V\) and \(c=\dim Z\). By the density assumption \(Z\)
meets the open set on which \(V\) is isomorphic to an open subset of a
smooth projective model \(\widetilde V\). Resolve the rational map to
obtain a smooth projective model \(W/L\) of \(Z\) and a morphism
\(e:W\to\widetilde V_L\) which is an immersion on a dense open subset.
The exact sequence
\[
 0\longrightarrow\Omega^1_{L/k}\otimes_L\mathcal O_W
  \longrightarrow\Omega^1_{W/k}
  \longrightarrow\Omega^1_{W/L}\longrightarrow0
\]
is a sequence of vector bundles. In its \(b\)-th exterior power, the
quotient with the fewest factors from the base is
\(
 \bigwedge^{b-c}\Omega^1_{L/k}\otimes_L\omega_{W/L}.
\)
The map from \(e^*\omega_{\widetilde V/k}\) to this quotient is
generically nonzero. Indeed, dominance over \(k\) gives \(b\) independent
absolute differentials, and their images span the \(c\)-dimensional
space of relative differentials at the generic point. Contracting the
first factor by a suitable \(L\)-linear functional gives a nonzero
regular homomorphism
\[
               e^*\omega_{\widetilde V/k}\longrightarrow\omega_{W/L}.
\]
Choose a pluricanonical system of generic rank \(b\) on \(\widetilde V\).
The generic point of \(Z\) maps into its full-rank locus by density.
The corresponding tensor power of the homomorphism preserves section
ratios. Their restrictions to \(W\) therefore have rank \(c\).
\end{proof}

\begin{prop}\label{rel}
Let \(S\) be an integral affine complex variety and let
\(Y\subseteq S\times\A^a\) be closed, integral and dominant over \(S\).
Assume that every component of the geometric generic fiber is of general
type. For each \(h\) there are a proper closed subset \(E\subsetneq Y\)
and an integer \(B\) such that
\[
                   \#(Y_s[K]\setminus E_s)\le B
\]
for all \(s\in S(\C)\) and all number fields \(K\subset\C\) of degree
at most \(h\).
\end{prop}

\begin{proof}
Fix the bound \(B\) of Arithmetic input~\ref{input} for the equations of
the fibers. Call an irreducible positive-dimensional subvariety of a
fiber exceptional if it is cut out in degrees at most \(B\) and fails to
be of general type. We show that their union is not dense in \(Y\).
The remaining zero-dimensional members of each arithmetic cover then
contribute at most \(B\) points.

Suppose to the contrary that the union is dense. A list of
\(\binom{a+B}{B}\) equations of degree at most \(B\) suffices for each
exceptional variety, by taking a basis of the span of its defining
equations and padding by zeros. Denote the list of coefficients by
\(\lambda\). Consider triples \((s,\lambda,p)\) with the list defining
an exceptional variety in \(Y_s\) and \(p\) any point on that variety.
In the closure of these triples choose an irreducible component \(R\)
dominating \(Y\) under \((s,\lambda,p)\mapsto(s,p)\). After removing the
other components the triples are dense in \(R\). Let \(T\) be the closure
of the image of \(R\) in the \((s,\lambda)\)-space.

Over the geometric generic point of \(T\) the reduced zero set of the
list is nonempty, positive-dimensional, irreducible, and contained in
\(Y_s\). To justify this, containment and nonemptiness are constructible
tests by Chevalley's theorem~\cite{spread}. If the generic set were
finite, the same bound on its cardinality would hold on an open set by
testing for tuples of distinct points. If it were reducible, two
polynomials defined over a finite extension of \(\C(T)\) would have
product zero on it while neither vanished identically. These three
tests would persist over a nonempty open of a finite dominant cover of
\(T\). Its image contains a nonempty open of \(T\), contrary to the
dense set of irreducible examples.

Inside an algebraic closure of \(\C(R)\), put \(k=\overline{\C(S)}\)
and \(L=k\C(T)\). Write \(Z/L\) for the reduced zero set just obtained.
The point \(p\) at the generic triple is generic over \(k\) on a
component \(V\) of the geometric generic fiber of \(Y\), since \(R\)
dominates \(Y\) and \(k/\C(S)\) is algebraic. The geometrically integral
\(Z\) contains this point after extending scalars. Consequently \(Z\)
lies in \(V_L\) and its image in \(V\) is dense. Lemma~\ref{moving}
shows that \(Z\) is of general type.

We spell out why this last conclusion contradicts the choice of \(T\).
Over a finite extension of \(\C(T)\), choose a smooth projective model
of the generic zero set, mutually inverse birational charts, and
pluricanonical sections whose ratios have a nonzero differential minor
of full rank. If the list generates a nonradical ideal, include generators
of the generic radical and the ideal containments in both directions,
up to powers. These preserve equality of the underlying zero sets.
Spread out these finite data over a dominant generically finite cover
of \(T\), shrinking the base as necessary~\cite{spread}.
The projective fibers can be taken smooth and geometrically integral.
The charts and the locus of the nonvanishing minor remain nonempty,
and the identities for the sections on overlapping trivializations
persist. At every exceptional sample in the image of this open, the
affine variety is irreducible, so the nonempty birational chart is dense.
It follows that this sample is of general type, a contradiction.
Taking the closure of the exceptional union for \(E\) proves the result.
\end{proof}

\section{Collision equations, entropy and specialization}\label{sec:3}

\subsection{Passing to generic coefficients}

Suppose Theorem~\ref{main} fails for some fixed \(d,l,\varepsilon\). We can take
\(0<\varepsilon<1\). The reduction in Section~\ref{sec:1} gives a sequence of
nonspecial indecomposable polynomials \(h_i\), sets \(A_i,B_i\) of size \(n_i\) in
fields \(K_i\) of degree at most \(l\), with \(n_i\to\infty\) and
\[
            |h_i(A_i,B_i)|\le n_i^{2-\eta},\qquad \eta=\varepsilon/2.
\]
Choose a subsequence with minimal Zariski closure \(T\) of the coefficient vectors
over \(\mathbb C\), using the descending chain condition. Then \(T\) is
irreducible and each proper closed subset of \(T\) contains only finitely many
terms. This formulation includes a constant sequence of polynomials. The geometric
generic polynomial \(h\) over \(T\) is indecomposable, depends on both variables
and is nonspecial. All these conditions are constructible by Chevalley's theorem
applied to polynomial coefficient equations in bounded degrees. The possible
degrees of nonconstant constituents are bounded by \(d\).

Geometric assertions about this generic polynomial can be checked over \(\mathbb
C\). More precisely, choose a finitely generated field of definition of \(T\) and
the equations in question, take the generic point over that field, and embed its
algebraic closure in \(\mathbb C\). Geometric irreducibility, differential ranks,
genus and general type are unchanged by extension of algebraically closed fields.
For the last assertion use a smooth projective model in characteristic zero and
flat base change of global sections. We will occasionally make further generic
choices in this way.

\subsection{Networks and their algebraic variety}

A network is a finite ordered system of equations. Each variable has
one of two types, \(X\) or \(Y\), corresponding to the sets \(A_i\) and
\(B_i\). At any stage one may introduce a fresh variable. An operation,
which we call a \emph{gate}, takes an available pair \((L,T)\) of
types \(X,Y\) and replaces it with a new pair \((R,B)\) of the same
types subject to the equation
\begin{equation}\label{gate}
                         h(L,T)=h(R,B).
\end{equation}
We call the two pairs the input and output \emph{slots}. A variable
used as an input cannot be used again. Variables no longer needed may
be set aside. The available variables at any stage form a \emph{cut}.
The configuration records the full history, including the variables
that have already been used. For \(m\) gates and \(P\) fresh variables
it has \(2m+P\) coordinates. In the systems below the \(P\) fresh
variables and the \(P\) variables never used as inputs are distinct.
They form the \emph{boundary}.

\begin{lem}\label{network-dimension}
For the geometric generic polynomial \(h\), the configuration variety
is integral of dimension \(m+P\). The fresh coordinates together with
the \(X\)-output of every gate form a transcendence basis.
\end{lem}
\begin{proof}
The map \(h:\mathbb A^2\to\mathbb A^1\) is flat, since its coordinate ring is
torsion-free over the polynomial ring in one variable. Its generic level is
geometrically integral by Stein's theorem on noncomposite polynomials in characteristic zero.
See Bodin, D\`ebes and Najib~\cite[\S1.1]{BDN} and
Raz, Sharir and Solymosi~\cite[Theorem~4]{RSS}. Inductively the cut has dominant projection to its whole
coordinate space. This holds upon inserting fresh coordinates or forgetting
coordinates, and at a gate one can copy the input to the output. Thus each input
level is transcendental over the constants. The next coordinate ring is flat over
the preceding domain by base change, and embeds in its localization over that
domain's fraction field, which is a domain by geometric integrality of the generic
level. The dimension increases by one per gate, as claimed. A system of
algebraically independent coordinates is given by the \(P\) fresh variables and
the \(X\)-output of each gate, since the remaining output is algebraic over these
and the previous history, with generically nonconstant polynomial in that output.
\end{proof}

In the rectangular case the network has \(p\) rows and \(q\) columns. Its
horizontal edges carry \(X\)-variables and its vertical edges carry
\(Y\)-variables. Each gate equates the value on its left and top edges to that on
its right and bottom edges. It is built from northwest to southeast, so \(m=pq,\
P=p+q\). All exterior edges form the boundary. In coordinates, with horizontal
variables \(X_{i,j}\) and vertical
variables \(Y_{i,j}\), the equations are
\[
 h(X_{i,j-1},Y_{i-1,j})=h(X_{i,j},Y_{i,j})
              \qquad(1\le i\le p,\ 1\le j\le q).
\]
The boundary consists of \(X_{i,0},X_{i,q},Y_{0,j},Y_{p,j}\).
Section~\ref{sec:4} uses a different arrangement of the same equations.

\subsection{Entropy and the boundary}
The sampling rule is an instance of conditionally independent
trials. For the entropy identity see Tao~\cite[\S2, (22)]{TaoE}.
Gowers, Green, Manners and Tao~\cite[proof of Lemma~A.2, (A.17)]{GGMT}
use two copies of a pair conditioned on its sum. We use the following
finite law, written explicitly as \texttt{v003468} in
\texttt{M77800.lean} of~\cite{coupling}.
Let \(\mu\) be a probability law on a finite set and let \(W\) be an
observable. Conditional on the observation, sample twice independently.
For \(u,v\) in the support of \(\mu\) the joint law is
\[
    \Pr(U=u,U'=v)
       =\frac{\mu(u)\mu(v)\mathbf 1_{\{W(u)=W(v)\}}}
                   {\mu\{q:W(q)=W(u)\}}.
\]
Both marginals equal \(\mu\). We will use the uniform measure on
\(A_i\times B_i\), with \(W=h_i\).

\begin{prop}[Counting criterion]\label{count}
Suppose a fixed network for the geometric generic \(h\) has dominant projection to
its \(2P\) boundary variables, and every component of its geometric generic
boundary fiber has general type. If \(m\eta>P\), the assumed sequence is
impossible.
\end{prop}
\begin{proof}
Write \(n=n_i\) and sample the fresh coordinates independently and uniformly. Each
time a gate is reached, draw its output uniformly among the pairs with the same
\(h_i\)-value as the input, independently of earlier data given the input. The
available coordinates have their independent uniform law after each step, since
the new pair has the uniform product law and the other live coordinates are
independent of the pair used. Consequently for a uniform pair \(U\) in \(A_i\times
B_i\) the entropy gain at every gate, conditional on the entire history, is
\[
           H(U\mid h_i(U))=2\log n-H(h_i(U))\ge\eta\log n.
\]
This identity holds after averaging over the history. Given the history, the new
pair is uniform on its prescribed level. The level itself has the same
distribution as \(h_i(U)\). For the full configuration \(Z\) and the boundary
\(b\) the chain rule gives
\[
          H(Z\mid b)\ge H(Z)-H(b)\ge (m\eta-P)\log n .
\]

We check that the sampled configurations escape every fixed proper closed
exception in the main total component. A gate has probability at most
\(n^{-\eta/2}\) of encountering a level of cardinality less than \(n^{\eta/2}\),
by summing over image values. There are at most \(d\) choices of \(X\) making a
\(Y\)-slice constant, by looking at one nonzero coefficient of a positive power of
\(Y\). All table entries with one of the corresponding constant values number
\(O_d(n)\), by the Schwartz--Zippel bound
\cite[Lemma~A.4]{RSZ}. Except on these bad
histories the conditional mass of any one \(X\)-output is at most
\(dn^{-\eta/2}\). A fresh coordinate has atom size \(1/n\). For any fixed degree
bound a nonzero polynomial in the \(P+m\) free coordinates therefore vanishes with
probability \(o(1)\), uniformly in its coefficients. Induct on the last free
coordinate, first excluding vanishing of its nonzero leading coefficient as a
polynomial in that coordinate, then using the univariate root bound conditional on
the entire previous history.

Consider the full affine configuration family over \(T\). It has a unique
component \(Y\) dominating \(T\) by the integrality calculation. Shrink \(T\) to
an affine open avoiding the images of the other components. The boundary map to
\(S=T\times\mathbb A^{2P}\) is dominant, so Proposition~\ref{rel} applies to
\(Y\to S\). Any fixed proper closed exception \(E\subset Y\) projects into a
proper closed subset after taking closure of its image in \(T\times\mathbb
A^{P+m}\) under the free coordinates, by dimension. A nonzero polynomial on this
product vanishing there remains nonzero in the free coordinates at \(h_i\) for all
sufficiently large \(i\), by minimality of \(T\). Thus \(\Pr(Z\in E)=o(1)\).

In particular we can take the exception in Proposition~\ref{rel}. Off it there are
at most \(B_0\) possibilities per boundary, with \(B_0\) independent of \(i\),
since the input theorem uses just the field of the original coordinates. Splitting
the conditional entropy according to the indicator of \(E\) gives
\[
 H(Z\mid b)\le\log 2+\log B_0+\Pr(Z\in E)(2m+P)\log n=o(\log n),
\]
contradicting \(m\eta>P\).
\end{proof}

\subsection{A volume criterion for general type}\label{volume}

We now explain how to verify the geometric hypothesis of Proposition~\ref{count}.
On a smooth complete-intersection chart of the full configuration (before fixing
boundaries), with equations \(F_j=0\) of independent differentials in coordinates
\(Z_i\), put
\[
                \Omega=\frac{\bigwedge_i dZ_i}{\bigwedge_j dF_j}.
\]
This denotes the residue, defined up to sign by wedging back with the equation
differentials. For a rational section \(\Psi=f\Omega^{\otimes k}\) of \(kK\), with
\(k=1\) or \(2\), its positive measure is \(|f|^{2/k}|\Omega|^2\). In coordinates
where the top form is the coordinate wedge, its squared modulus denotes the
product of ordinary planar area measures. This is the density of the
pluricanonical pseudonorm of~\cite[\S2.1]{CY}. By complex change of variables the
measure for \(\Omega\) equals the ambient area measure with one complex delta
constraint per equation. These integrals can be defined by local changes of
variables. Solving a constraint in a variable with nonzero partial derivative
inserts the inverse squared absolute derivative and sums over the simple branches.
In a triangular order the Jacobian is the product of the successive derivatives.
The formulas hold for nonnegative integrals on the chart by partitioning into
local inverse charts.

Take a smooth projective model relative to the boundary by resolving a projective
closure over the base, keeping a dense smooth open. Shrink the base to a smooth
open over which this map is smooth, by generic smoothness and properness. Choose a
nonvanishing top form on that open. For a prime divisor \(E\) of the model
dominating the base, write the pole weight of a function \(Z\) as
\(-\operatorname{ord}_E Z\). The weights of the boundary coordinates are zero. At
a general point, each of finitely many tested nonzero rational functions is a
power of a transverse parameter \(\tau\) times a unit. In a sufficiently small
fixed polydisc and the slab \(2^{-n-1}<|\tau|<2^{-n}\), their sizes are comparable
to the corresponding powers \(2^{n\,\mathrm{weight}}\). Here \(n\) indexes the
annuli. This transverse calculation is familiar from the study of
complex singularity exponents, compare Demailly and Koll\'ar
\cite[proof of Proposition~1.7(3)]{DK}.
Discarding proper analytic subsets of measure zero, this slab maps
injectively into the original chart. Its measure for \(\Psi\) is bounded below by
a positive constant times
\[
                   2^{-2n(1+\operatorname{ord}_E\Psi/k)} .
\]
Consequently, if the measure of the whole region specified by the size
conditions is \(O(2^{-nD})\), then
\begin{equation}\label{mass}
                2\big(1+\operatorname{ord}_E\Psi/k\big)\ge D .
\end{equation}

To obtain the upper bound, regard the measure integral as a product of gate
kernels acting successively between the \(L^2\) spaces of cuts, with identity
operators on unaffected variables. Restrictions to shells or further single-slot
tests are included in the kernels. A boundary coordinate added or removed at an
intermediate step uses tensor product or contraction with its indicator, of norm
\(O(1)\). All set-aside or fresh variables in our networks are boundary variables.
By Fubini and the norm inequality the product of the gate bounds, times these
endpoint norms, suffices. For instance a kernel with constraint \(f(u)=g(v)\) and
slot multipliers \(a(u),b(v)\) has norm at most the product of the square roots of
the supremum densities of the two pushforwards of \(|a|^2du,|b|^2dv\) by \(f,g\).
Indeed its two factors through the common level space are the adjoint of weighted
composition and weighted composition. Here \(du,dv\) denote product area.

\begin{lem}\label{orders}
Suppose \(\Psi\) has nonnegative order along every prime divisor dominating the
base and strictly positive order along each such divisor at which one of a finite
list of rational functions has a pole. If the functions generate a field of full
transcendence degree on
each geometric generic fiber component, every such component is of
general type.
\end{lem}
\begin{proof}
The tensor power \(\Psi^{\otimes M}\) and its products by the listed functions are
regular over a shrunk base for \(M\) sufficiently large. Only finitely many polar
divisors occur. The images of the vertical ones can be removed by shrinking the
base, and regularity in codimension one suffices on the smooth model. Divide by
the pullback of the \(kM\)-th power of the base form and restrict to the geometric
generic fiber. The ratios of the resulting sections recover the listed functions.
They thus define a generically finite pluricanonical map on each
component.
\end{proof}

\subsection{Transferring a special component}

\begin{lem}\label{specialization}
Consider a one-parameter degeneration of the network equations, allowing
changes of the boundary coordinates as well. For nonzero parameter the coordinate
changes are invertible and take independent generic boundary values to generic
ones over the parameter field. Suppose that on the special fiber there is a
component dominant over the full boundary, of general type after generic boundary
fixing, and the equation differentials have full row rank with the boundary fixed
at its general point. Then the original projection is dominant, and at least one
geometric generic component of the original boundary fiber is of general type.

If the original configuration variety is integral, the conclusion holds for
every geometric generic component.
\end{lem}
\begin{proof}
Fix transformed boundary coordinates algebraically independent over a finitely
generated field of definition of the construction and work in \(\mathbb C\). At a
general point of a chosen geometric component with this boundary, the implicit
function criterion makes the total deformation smooth over the parameter curve.
The component is retained with multiplicity one in the closure of a generic fiber.
This already proves dominance for the original boundary projection, since the
generic parameter and transformed boundary give independent original boundary
coordinates over the field of definition. The actual component of the total family
through the smooth point has the expected dimension. Compactify it projectively
over the curve and resolve, keeping the smooth generic point of the chosen special
component~\cite[Theorem~27]{Kol}. Take Stein factorization~\cite[Tag 03H2]{spread} and the germ of the resulting normal, hence
smooth, curve at the point under that component. The morphism is projective with
connected fibers, the total space is normal and the strict transform of the chosen
component is birational to it.

By Takayama's lower semicontinuity theorem~\cite{Tak}, for each positive
pluricanonical degree the plurigenus of a general smooth fiber is at least the sum
of the birational plurigenera of the special components. For each fixed
pluricanonical degree the general value agrees with the geometric generic one by
cohomology and base change over the smooth open. Thus the generic fiber has the
required growth of plurigenera. This conclusion passes to the geometric generic
fiber of the original system by the independent boundary choices and base change.
If the original full configuration is integral, its geometric generic boundary
components are conjugate, so they all have general type.
\end{proof}

\section{Alternating critical points}\label{sec:4}

Call an irreducible polynomial in two variables \emph{mixed} if it
depends on both variables. Its zero locus then dominates both
coordinate lines. In this section we use mixed factors of the two
partial derivatives to produce a sequence of power maps of local
degrees at least two.

\begin{prop}\label{prop:alternating}
Suppose that the generic level of \(h\) is geometrically integral and
that both the numerator and the denominator of \(h_x/h_y\), in lowest
terms, have a mixed factor. For every \(\eta>0\) there is a network
with \(m\) gates and \(P\) fresh coordinates such that \(m\eta>P\),
the projection to the \(2P\) boundary coordinates is dominant, and
every component of its geometric generic fiber is of general type.
\end{prop}

\subsection{Local coordinates at the critical points}
Suppose that a mixed irreducible polynomial \(g\) divides both
\(h_x\) and \(h_y\). In characteristic zero the vanishing of the
differential of \(h\) along \(g=0\) makes \(h\) constant there. Write
\(h-c=g^e q\) with \(g\nmid q\). Neither \(g_x\) nor \(g_y\) vanishes
identically on \(g=0\), so both partials of \(h\) have order exactly
\(e-1\) along this curve. It follows that each mixed factor surviving
in the reduced quotient gives a curve on which just one of the two
partials vanishes generically.

Fix \(L\ge6\). Give the positions \(0,\ldots,L\) alternating types
\(X,Y\), beginning with \(X\). Let \(H_i(S,T)\) be \(h(S,T)\) or
\(h(T,S)\), according as position \(i-1\) has type \(X\) or \(Y\).
Choose \(a_0,\ldots,a_L\) so that for each \(1\le i\le L\)
\[
  \partial_1 H_i(a_{i-1},a_i)\ne0,\qquad
  r_i=\operatorname{ord}_{T=a_i}\bigl(H_i(a_{i-1},T)-H_i(a_{i-1},a_i)\bigr)\ge2 .
\]
Indeed, start with \(a_0\) transcendental over a finitely generated
field of definition for \(h\) and the critical curves. At each step
choose a point over \(a_{i-1}\) on the appropriate mixed critical
curve. Dominance over both axes makes the new point generic on the
curve and \(a_i\) transcendental over the same field. The order
\(r_i\) is finite since a generic slice is nonconstant.

Define \(w_L=1\) and \(w_{i-1}=r_i w_i\) recursively. In the Taylor
expansion at the chosen point the terms of least
positive weight are linear in the first displacement or of degree
\(r_i\) in the second. More precisely,
\begin{equation}\label{eq:alt-expansion}
\begin{aligned}
 &H_i(a_{i-1}+t^{w_{i-1}}A,a_i+t^{w_i}U)-H_i(a_{i-1},a_i)\\
 &\hspace{3em}=t^{w_{i-1}}\bigl(c_i A+b_i U^{r_i}\bigr)
               +O(t^{w_{i-1}+1}), \qquad c_i b_i\ne0 .
\end{aligned}
\end{equation}
The error here is a polynomial divisible by \(t^{w_{i-1}+1}\).

\subsection{The network}
Choose \(K\ge6\) and \(s>L\). In each block \(j=1,\ldots,K-1\)
place \(s\) disjoint paths of length \(L\), indexed by
\(z\in\mathbb Z/s\mathbb Z\). Their vertices have the types just
specified. The edge at position \(i\) joins vertices \(i-1\) and
\(i\), and its value is \(H_i\) evaluated on that ordered pair.

For \(0\le j<K\), \(1\le i\le L\) and \(j\equiv i\pmod2\), place a
gate equating the values of the two edges at position \(i\) on paths
\[
                  (j,z)\quad\text{and}\quad (j+1,z+i)
                   \qquad(z\in\mathbb Z/s\mathbb Z).
\]
In the exterior blocks \(0,K\) each edge used in this rule is a
separate path of length one with its own two vertices, retaining
their position indices. Each edge occurs in exactly one gate.
Moreover, no two paths are paired twice, since different positions
give different shifts modulo \(s\). This last property will force
strict positivity of a divisorial order.

Let \(P\) be the number of paths, including those of length one, and
\(m\) the number of gates. There are \(2m+P\) vertices, with
\[
        m\ge Ks\lfloor L/2\rfloor,\qquad P\le (K-1)s+2Ls .
\]
Take both endpoints of every path as boundary coordinates. Process
the interfaces in increasing order of \(j\), using the pair in block
\(j\) as input and the pair in block \(j+1\) as output. Within any
interior block the edges supplied by the previous interface are
pairwise disjoint, as are those consumed at the next interface.
Every interior vertex of a path occurs once in each role. The
remaining vertices are endpoints, introduced as fresh coordinates or
set aside as final outputs. Exactly \(P\) are fresh, as the gates
supply \(2m\) vertices in all.

Thus the sampling rule in Section~\ref{sec:3} applies. In particular,
the newly supplied coordinates of any one block, together with its
fresh endpoints, have the independent uniform law. The same section
shows that the affine configuration variety for \(h\) is integral
of dimension \(m+P\).

\subsection{The limiting equations and the boundary map}
Replace each coordinate at position \(i\) by \(a_i+t^{w_i}Z\), including
the boundary coordinates. For each gate subtract the two expansions
\eqref{eq:alt-expansion} and divide by \(t^{w_{i-1}}\). Rescaling the
\(Z\)'s at position \(i\) by a common nonzero constant \(\lambda_i\),
chosen recursively so that
\(b_i\lambda_i^{r_i}=c_i\lambda_{i-1}\), gives the special equations
\begin{equation}\label{eq:alt-power}
           F=A+U^{r_i}-B-V^{r_i}=0 .
\end{equation}
Here \((A,U)\) and \((B,V)\) are the two slots of a gate at position
\(i\). The transformation is invertible for \(t\ne0\) and carries
independent boundary parameters to independent boundary parameters
over the field containing \(t\).

\begin{lem}\label{lem:alt-rank}
The variety defined by \eqref{eq:alt-power} with free endpoints is
integral. At its general point the Jacobian of the gate equations in
the interior variables has row rank \(m\). The boundary projection
is therefore dominant, with generic fiber of dimension \(m-P\).
\end{lem}
\begin{proof}
For integrality, order the gates by increasing position \(i\) rather
than by block. Start with the independent initial coordinates of all
paths. At each gate the two preceding coordinates have nonzero
difference in the field constructed so far. Indeed, each of the
two new coordinates produced at a gate is transcendental over the
field of earlier positions, and different gates at the same position
have independent choices. The two coordinates produced together are
distinct because their \(r_i\)-th powers differ. These observations
give the induction, including the independent starts of the paths of
length one. To justify the field construction, for \(c=B-A\ne0\)
the polynomial \(U^{r_i}-V^{r_i}-c\) is absolutely irreducible by
Eisenstein's criterion at a simple root of \(V^{r_i}+c\) over the
algebraic closure of the preceding field. Monicity in \(U\) embeds
the new ring into the corresponding extension over that field.
This also proves the asserted independence between gates at a fixed
position. We can now work on the dense open set where all vertex
coordinates and all the differences \(B-A\) are nonzero.

Form a graph with one vertex for each gate. Each interior coordinate
joins the two gates in which it occurs. Forgetting \(z\) gives a
finite graph covering of the graph on the pairs \((j,i)\) of the
prescribed parity in the rectangle, with diagonal steps
\((\pm1,\pm1)\). In fact each admissible step lifts uniquely since
each matching is a bijection. The base graph is connected. From
any vertex one can decrease \(j\) to zero while keeping \(i\) in the
allowed interval, and the even positions along \(j=0\) are connected
by two-step paths. The base contains the cycle
\[
 (0,2),\ (1,1),\ (2,2),\ (1,3),\ (0,2).
\]
Every covering component therefore contains a simple cycle, obtained
by lifting repetitions of this cycle up to the first return.

Suppose there were a nontrivial linear dependence of the Jacobian
rows over the function field. The two derivatives at every shared
coordinate are nonzero, so on some connected component all the row
multipliers would be nonzero. For a coordinate \(U\) at position
\(i\), the ratio of the multipliers at the neighboring gates, taken
from position \(i\) to \(i+1\), is \(\pm r_i U^{r_i-1}\).
Multiplying these ratios around a simple cycle gives a monomial
relation. Let \(i\) be the largest position of a shared coordinate
on that cycle. Each such coordinate occurs exactly once with
exponent \(\pm(r_i-1)\), and the lower positions contribute a factor
in the field of earlier positions. On \(U^{r_i}-V^{r_i}=c\ne0\)
no nontrivial Laurent monomial in \(U,V\) is constant, as the orders
at \(U=0\) and \(V=0\) show. Independence of the gates at position
\(i\) now contradicts the relation. This proves the rank assertion.
The Jacobian criterion gives smoothness of the boundary projection
at a general point, and the dimension follows by subtraction.
\end{proof}

\subsection{A bicanonical form on the limit}
Let \(\Omega\) denote the residue of the full system
\eqref{eq:alt-power}, with all vertex variables included. Consider
the rational bicanonical form
\begin{equation}\label{eq:alt-form}
 \Theta=\left(\prod_{\text{slots }(A,U)} U^{r_i-2}\right)
          \Omega^{\otimes2},
 \qquad
 \Omega=\frac{\bigwedge_{\text{vertices}}dZ}
              {\bigwedge_{\text{gates}}dF}.
\end{equation}
Both slots of every gate occur in the product. With this choice the
exponents are integral even when some \(r_i\) are odd.

\begin{lem}\label{lem:alt-order}
On a smooth projective model over the boundary, let \(E\) be a prime
divisor dominating the boundary space. In each slot \((A,U)\) put
\(p=-\operatorname{ord}_E A\) and \(u=-\operatorname{ord}_E U\). Then
\begin{equation}\label{eq:alt-order}
           \operatorname{ord}_E\Theta+2\ge D,\qquad
           D=\sum_{\text{slots }(A,U)}(p-r_i u)_+ ,
\end{equation}
where \(x_+=\max(x,0)\). In particular \(\Theta\) has nonnegative
order at \(E\), and positive order if a vertex coordinate has a pole.
\end{lem}

\begin{proof}
Write \(d\sigma\) for planar area measure. On the annuli
\(|A|\asymp 2^a\), \(|U|\asymp 2^b\), the pushforward under
\((A,U)\mapsto A+U^r\) of
\[
             |U|^{2(r-2)}\,d\sigma(A)\,d\sigma(U)
\]
has density bounded by \(C_r 2^{2\min((r-1)b,a-b)}\). Integration in
\(A\) first gives the exponent \(2(r-1)b\). Integration in \(U\)
first, with at most \(r\) branches and Jacobian
\(r^2|U|^{2(r-1)}\), gives \(2(a-b)\).

The measure associated with \eqref{eq:alt-form} contributes
\(|UV|^{r_i-2}\) at each gate, the square root of the product of
the two slot weights just used. By Cauchy--Schwarz on the common
level, the \(L^2\) operator norm of the gate is bounded by the product
of the square roots of the two density bounds. Compose the operators
in increasing block order, as in Section~\ref{sec:3}. Each equation
is a submersion in its output pair since its derivative in \(B\) is
\(-1\), so this order of integration gives the residue measure.
Inserting or removing an endpoint costs \(O(1)\) in norm because all
endpoint weights vanish.

For annulus exponents \(a=np+O(1)\), \(b=nu+O(1)\) the exponent in
the square root of each bound is
\[
       n\min\{(r_i-1)u,p-u\}+O(1)
          =n\bigl(p-u-(p-r_i u)_+\bigr)+O(1).
\]
The \(p-u\) terms telescope on every path, so the total measure of
these annuli is \(O(2^{-nD})\). Comparing with a transverse slab at
\(E\) gives \eqref{eq:alt-order}.

It remains to determine when \(D\) can be small. For integral \(p,u\)
we have
\[
  (p-r_i u)_+\ge
    \mathbf 1_{\{p>0,\ u\le0\}}+
    2\mathbf 1_{\{p\ge0,\ u<0\}} .
\]
Thus every path with a positive weight contributes at least one at
its last descent to a nonpositive weight. A path with a negative
weight contributes at least two more at its first negative entry.
The inequality accounts for both contributions even if they occur
at the same slot.

Suppose some weight is positive. At the first such position the
preceding weights are nonpositive, so \eqref{eq:alt-power} forces
the other slot at that gate to have positive following weight as
well. If \(D\le2\), exactly these two paths have positive weights
and there are no negative weights. At the position immediately
after the last positive entry in the configuration, both following
weights are nonpositive. The two preceding entries must then
both have positive weight at the gate in question, since otherwise
there would be a unique term of maximal pole order. This pairs
the same two paths a second time, contrary to the choice of shifts.
Consequently a pole forces \(D\ge3\).

If there are no poles but some weight is negative, then \(D\ge2\).
Finally, if all weights vanish the variables are units at \(E\).
The affine system is smooth there by the triangular Jacobian in
the output variables \(B\) in block order. Its residue and the
coefficient in \eqref{eq:alt-form} are regular, hence so is their
pullback. This proves the assertion in all cases.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:alternating}]
By Lemma~\ref{lem:alt-order}, a sufficiently high tensor power of
\(\Theta\) and its products by the vertex coordinates are regular
over a dense open subset of the boundary space. Dividing by the
corresponding power of a boundary volume form and restricting to
the geometric generic fiber gives pluricanonical sections whose
ratios recover all vertex coordinates. Each component is therefore
of general type.

Lemma~\ref{lem:alt-rank} supplies the full rank with fixed boundary
needed for the specialization argument of Section~\ref{sec:3}.
Applying it to \eqref{eq:alt-expansion} gives dominance of the
original boundary projection and general type for at least one
component of its geometric generic fiber. Since the full original
configuration is integral, these components are conjugate, and the
conclusion holds for all of them.

Take \(K=L\) even with \(K>\max\{6,12/\eta\}\) and set \(s=L+1\).
Each exterior interface contributes \(Ks/2\) paths of length one.
Thus \(m=K^2s/2\), \(P=(2K-1)s\), and \(m\eta/2>3Ks>P\).
\end{proof}

The counting criterion of Section~\ref{sec:3} now excludes this case
for the sequence of counterexamples. The choices of the centers
and the changes of coordinates were confined to the geometric
argument.

\section{The genus of a row collision curve}\label{sec:5}

Let \(h\in\mathbb C[x,y]\) be indecomposable and depend on both
variables. Regard \(x\) as an indeterminate. We call a finite critical
value of the row \(Y\mapsto h(x,Y)\) \emph{moving} if it lies outside
\(\mathbb C\) in \(\overline{\mathbb C(x)}\). We shall distinguish a
critical point from its value. A constant critical point can have a
moving value.

For independent \(x,x'\), define the row collision curve over
\(\Omega=\overline{\mathbb C(x,x')}\) by
\begin{equation}\label{eq:row-curve}
                   h(x,Y)=h(x',Z).
\end{equation}
These are the collision curves used by Raz, Sharir and Solymosi
\cite[\S4, (8)]{RSS}. We study their genus, always computed on a
smooth projective model, because it controls the number of solutions
in a fixed pair of rows.

For separated-variable equations, Bilu and Tichy
\cite[Theorem~1.1]{BT} treat infinitely many rational solutions with
bounded denominator. Avanzi and Zannier~\cite[Theorem~1]{AZ} study
genus one for coprime degrees. For equal degrees, An and Diep
\cite[Theorem~4]{AD} classify the cases of genus at most one when
each polynomial is injective on its critical set. Our rows may have
several critical points above one value. We use the independence of
\(x,x'\), which forces every shared branch value to be constant.

\begin{prop}\label{prop:row-classification}
Suppose that every critical point with moving value belongs to
\(\mathbb C\), and that some irreducible component of
\eqref{eq:row-curve} has genus at most one. Then \(h\) has one of the
following forms, with \(k\ge1\) an integer and \(C\in\mathbb C\).
\begin{equation}\tag{I}\label{eq:class-I}
 h=C+A(x)\bigl(U(x)Q(y)+V(x)\bigr)^k,
\end{equation}
where \(A,U,V\in\mathbb C[x]\), \(AU\ne0\), and
\(Q\in\mathbb C[y]\) has degree one, two or three. Here one may take
\(A=1\), \(C=0\) if \(k=1\). The second form is
\begin{equation}\tag{II}\label{eq:class-II}
 h=C+R(x)\bigl(D(x)(y-\gamma)-aP(x)\bigr)^{ka}
          \bigl(D(x)(y-\gamma)+bP(x)\bigr)^{kb},
\end{equation}
where \(\gamma\in\mathbb C\), the polynomials \(R,D,P\in\mathbb C[x]\)
are nonzero, \(\gcd(D,P)=1\), and \(a,b\) are coprime positive integers
with \(a+b\ge3\). In \eqref{eq:class-II}, \(RP^{k(a+b)}\) is
nonconstant.

If there are no moving critical values, \eqref{eq:class-I} holds
with \(Q\) linear even without the genus hypothesis. Otherwise in
\eqref{eq:class-I} we obtain \(\deg Q\in\{2,3\}\), and all finite
critical values of \(A^{1/k}(UQ+V)\) are moving.
\end{prop}

\subsection{The genus condition for a sequence of small images}

\begin{lem}\label{lem:row-genus}
For the geometric generic polynomial \(h\) of the sequence in
Section~\ref{sec:3}, the curve \eqref{eq:row-curve} has an irreducible
component of genus at most one.
\end{lem}

\begin{proof}
Let \(D\) bound the total degrees of the \(h_i\). In the space of
bivariate polynomials of degree at most \(D\), consider the locus
consisting of zero and the polynomials having an irreducible factor
of genus at most one. This locus is constructible. Indeed,
factorizations are described by coefficient equations of bounded
degree, so irreducibility is constructible. On the irreducible locus
one can stratify by genus. On each irreducible parameter space take
a smooth projective model of the generic curve and spread it out
together with the birational charts over a nonempty open set,
passing to a finite cover if necessary. Genus is locally constant
in a smooth proper family of geometrically integral curves.
Chevalley's theorem and Noetherian induction give the stratification.
Projecting the equations for a factor and its cofactor gives the
asserted locus.

Suppose all components in \eqref{eq:row-curve} have genus at least
two. Substitute the coefficients of \(h(x,Y)-h(x',Z)\) in a fixed
finite Boolean description of the locus above. Off the union of the
zero sets of the tests that are nonzero polynomials in \(x,x'\),
all tests have the same truth values as at the generic row pair.
The distinction between identically zero and nonzero tests persists
for \(h_i\) for all sufficiently large \(i\). Indeed, an identity in
\(x,x'\) amounts to the vanishing of finitely many coefficients, and
the sequence eventually avoids every proper closed subset of its
coefficient variety \(T\). The exceptional row pairs in \(A_i^2\)
therefore number \(O_D(n_i)\), by the polynomial zero bound on a
Cartesian product.

Write \(n=n_i\), and remove from \(A_i\) the \(O_D(1)\) rows where
\(h_i\) is constant in its second variable. For each exceptional pair
of remaining rows, fixing \(Y\in B_i\) leaves at most \(D\) choices
of \(Z\), so the cost per pair is \(O_D(n)\). For every other pair
the uniform covering bound in Section~\ref{sec:2} gives
\(O_{D,l}(1)\) solutions in \(B_i^2\). Indeed, any positive-dimensional
irreducible closed subset of that curve would be a component of genus
at least two. The points are counted in the original coordinates
\(Y,Z\), regardless of the fields of definition of the components.
The total number of collisions is thus \(O_{D,l}(n^2)\). By
Cauchy--Schwarz the \(n(n-O_D(1))\) remaining inputs give
\(\gg_{D,l}n^2\) distinct values, contradicting Section~\ref{sec:3}.
\end{proof}

\subsection{Removing a power from the row}

Choose \(k\) maximal such that \(h=C+H^k\) for some \(C\in\mathbb C\)
and \(H\in\overline{\mathbb C(x)}[Y]\). For \(k=1\) take \(C=0\)
and \(H=h\). Separability over \(\mathbb C(x)\) shows that in the
primitive part of \(h-C\) over \(\mathbb C[x]\) every irreducible
factor has multiplicity divisible by \(k\). We may thus write
\begin{equation}\label{eq:class-extraction}
 h=C+A(x)q(x,Y)^k,\qquad H=A(x)^{1/k}q(x,Y),
\end{equation}
with \(q\in\mathbb C[x,Y]\), taking \(A=1\) for \(k=1\).

The Galois group of \(\mathbb C(x)(A^{1/k})/\mathbb C(x)\) acts on
\(H\) by all scalars in \(\mu_k\). Indeed the field contains every
root of \(T^k-A\). If the group had order \(e<k\), then \(H^e\)
would lie in \(\mathbb C(x)[Y]\) and be integral over
\(\mathbb C[x,Y]\). By normality it would belong to
\(\mathbb C[x,Y]\), decomposing \(h\) through \(C+T^{k/e}\).

We shall use the following rigidity consequence of maximality.

\begin{lem}\label{lem:class-rigidity}
Over any algebraically closed extension of \(\overline{\mathbb C(x)}\),
there is no decomposition \(H=P(R(Y))\) with \(P,R\) polynomials,
\(\deg P>1\), and all finite critical values of \(P\) in \(\mathbb C\).
\end{lem}

\begin{proof}
We first use finiteness of the polynomial Lyashko--Looijenga
map~\cite[\S3.1, p.~492]{Lando}. We give the argument with
multiplicities, since several critical values may coincide.
An affine change in the intermediate coordinate makes \(P\) monic
and centered, meaning that the coefficient of \(T^{j-1}\) is zero
for \(j=\deg P\). We first show that \(P\in\mathbb C[T]\).
List the critical points \(\rho_1,\ldots,\rho_{j-1}\) with
multiplicities and prescribe their values \(s_i=P(\rho_i)\).
We have
\[
 P'(T)=j\prod_{i=1}^{j-1}(T-\rho_i),\qquad
 \sum_i\rho_i=0,\qquad
 P(\rho_i)-P(\rho_1)=s_i-s_1 .
\]
By integrating the derivative, the left sides of the difference
equations are homogeneous of degree \(j\) in the \(\rho_i\).
A solution at infinity of the homogenized equations would give a
centered polynomial whose critical points all map to a single
value. If the fiber over this value has \(b\) distinct roots, it
accounts for \(j-b\) roots of the derivative with multiplicity.
Thus \(b=1\), and centering forces every \(\rho_i=0\), which is
impossible at infinity. The solution set is both affine and
projective, hence finite. All the \(\rho_i\) lie in \(\mathbb C\),
and \(s_1\) determines the constant term over the same field.

Now put \(P_*(T)=C+P(T)^k\), of degree \(m=jk>k\).
In \(P_*(R)=h\), comparison of leading coefficients and then of
successively lower coefficients shows that \(R\) is defined over
\(\overline{\mathbb C(x)}\). For a conjugate \(\widetilde R\) over
\(\mathbb C(x)\), let \(\lambda\) be the ratio of its leading
coefficient to that of \(R\). Then \(\lambda^m=1\).
If \(\widetilde R-\lambda R\) had positive degree \(b<\deg R\),
the difference \(P_*(\widetilde R)-P_*(R)\) would have a nonzero
term in degree \((m-1)\deg R+b\) from the leading power alone.
Hence \(\widetilde R=\lambda R+\mu\), and substitution gives
\(P_*(\lambda T+\mu)=P_*(T)\).

The affine symmetries of \(P_*\) form a finite cyclic group. In
fact, after centering \(P_*\), comparison of the two highest
coefficients forces every symmetry to be multiplication by an
\(m\)-th root of unity. If the group has order \(e\), the centered
polynomial is \(P_0(T^e)\) with \(P_0\in\mathbb C[T]\). Under the
corresponding translation of \(R\) to \(R_0\), all conjugations fix
\(R_0^e\). As \(P_0(R_0^e)=h\), normality again implies that
\(R_0^e\in\mathbb C[x,Y]\). Indecomposability of \(h\) forces
\(\deg P_0=1\), hence \(e=m\). Absorbing the nonzero leading scalar
into an \(m\)-th power gives \(h=C'+(H')^m\), contrary to the
choice of \(k\).
\end{proof}

If \(h\) has no moving critical values, neither does \(H\), since
\(h_y=kH^{k-1}H_Y\). Applying Lemma~\ref{lem:class-rigidity} with
\(P=H\) and \(R(Y)=Y\) gives \(\deg_Y H=1\). This is
\eqref{eq:class-I} with \(Q\) linear. Henceforth assume that a
critical value moves. Then the critical points with moving values
for \(h\) and \(H\) coincide, with their ramification indices
unchanged. In the remainder of this section write \(d=\deg_Y H\),
so \(d\ge2\).

\subsection{Irreducibility of the reduced collision curve}

Take \(f(Y)=H(x,Y)\), \(g(Z)=H(x',Z)\) over \(\Omega\), with
independent choices of the radicals in \eqref{eq:class-extraction}.

\begin{lem}\label{lem:class-irreducible}
The polynomial \(f(Y)-g(Z)\) is irreducible in \(\Omega[Y,Z]\).
\end{lem}

\begin{proof}
We use the common-cover argument for separated-variable
polynomials of Fried~\cite[Proposition~2]{Fried}. See also
Pakovich~\cite[Corollary~4.2]{Pako}. We include the field calculation
to identify the possible branch locus.
Let \(t\) be transcendental over \(\Omega\), and let \(L_1,L_2\)
be the splitting fields of \(f(Y)-t,g(Z)-t\) over \(\Omega(t)\).
Suppose \(f(Y)-g(Z)\) is reducible. By Gauss's lemma, \(f(Y)-t\)
becomes reducible after adjoining a single root of \(g(Z)-t\),
and hence over \(L_2\). Consequently
\[
 N=\operatorname{Gal}(L_1/(L_1\cap L_2))
       \ \triangleleft\ G=\operatorname{Gal}(L_1/\Omega(t))
\]
is intransitive on the roots of \(f(Y)-t\). If \(G_\alpha\) is the
stabilizer of one root \(\alpha\), then \(NG_\alpha\) is a proper
subgroup of \(G\), since its orbit on \(\alpha\) is the \(N\)-orbit
and \(G\) is transitive. Its fixed field \(E\) satisfies
\[
 \Omega(t)\subsetneq E\subseteq
                \Omega(\alpha)\cap (L_1\cap L_2).
\]

A finite branch value of \(E/\Omega(t)\) must be a critical value of
both \(f\) and \(g\), since taking the Galois closure introduces no
branching away from the original branch locus. Such a value lies in
\(\mathbb C\), as the algebraic closures of \(\mathbb C(x)\) and
\(\mathbb C(x')\) inside \(\Omega\) intersect in \(\mathbb C\).
By L\"uroth's theorem \(E\) is rational. There is only one point
above infinity, since this is true of the full polynomial cover
\(t=f(\alpha)\). Choosing a coordinate on \(E\) with its sole
simple pole at that point yields \(f=P(R(Y))\), where both maps are
polynomials, \(\deg P>1\), and the finite critical values of \(P\)
are constant. This contradicts Lemma~\ref{lem:class-rigidity}.
\end{proof}

The components of \eqref{eq:row-curve} thus have equations
\(f(Y)-\zeta g(Z)=0\) for \(\zeta\in\mu_k\). All have the same genus.
Indeed, the two cyclic extensions in \eqref{eq:class-extraction}
admit independent scaling automorphisms over \(\mathbb C(x,x')\),
since the product of the two integral curves parameterizing the
radicals over \(\mathbb C\) is integral. By the genus hypothesis
of Proposition~\ref{prop:row-classification}, it now suffices to
treat \(f(Y)=g(Z)\) of genus at most one.

\subsection{The ramification profiles}

Let \(r\ge1\) be the total ramification of \(f\) over moving finite
critical values. Write \(s\) for the number of its constant finite
critical values. Over each such \(v\) list the multiplicities
\(e_1,\ldots,e_{k_v}\) of all points in the fiber, including simple
points. The same list occurs for \(g\), since the copies are conjugate
over \(\mathbb C\). Put
\[
 \Delta_v=\sum_{i,j=1}^{k_v}\bigl(e_i-\gcd(e_i,e_j)\bigr).
 \qquad
 r+\sum_v(d-k_v)=d-1 .
\]
The second equality counts the zeros of \(f'\).

Project the smooth projective model of \(f(Y)=g(Z)\) to the
\(Z\)-line. This map has degree \(d\). Over each moving critical
value of \(f\), the polynomial \(g\) has \(d\) unramified preimages.
Over a constant critical value the local equation is
\(u^{e_i}=w^{e_j}\) in suitable local parameters. It has
\(\gcd(e_i,e_j)\) branches, each of index \(e_i/\gcd(e_i,e_j)\)
over the \(w\)-line. The same computation at infinity, with both
indices \(d\), gives no ramification. Riemann--Hurwitz therefore
gives, for the genus \(g_{\rm curve}\),
\begin{equation}\label{eq:class-rh}
       2g_{\rm curve}-2=d(r-2)+\sum_v\Delta_v .
\end{equation}
This is the equal-degree case of the relative Riemann--Hurwitz
formula of Ding and Zieve~\cite[Theorem~1.1, (1.1.1)]{DZ} for the
branch data above. Thus \(r\le2\). No constant critical fiber can have a common divisor
greater than one among all its multiplicities. Otherwise \(f-v\)
and \(g-v\) would be powers of the same exponent, contradicting
Lemma~\ref{lem:class-irreducible}. In particular each such fiber
contains unequal multiplicities and contributes \(\Delta_v>0\).

If \(r=2\), \eqref{eq:class-rh} forces \(s=0\) and hence \(d=3\).
If \(r=1\) and \(s=0\), then \(d=2\). In both cases every root of
\(q_Y\) is constant by the hypothesis on moving values. Therefore
\(q_Y=U(x)Q'(Y)\) for some \(U\in\mathbb C[x]\) and
\(Q\in\mathbb C[Y]\) of degree \(d\). Integration gives
\eqref{eq:class-I} with the stated properties.

Suppose \(r=s=1\). The fiber above the constant critical value \(v\)
has precisely two points \(\alpha,\beta\), of coprime multiplicities
\(a,b\). These multiplicities are distinct since \(a+b=d\ge3\).
If \(k>1\), scaling \(H\) by \(\mu_k\) preserves the singleton
\(\{v\}\), so \(v=0\). Thus in either case \(\alpha,\beta\) lie in
\(\mathbb C(x)\). Indeed, they are distinguished by their
multiplicities in \(q\) for \(k>1\), or in \(h-v\) for \(k=1\).
Logarithmic differentiation of \(f-v\) gives the remaining critical
point
\[
 \gamma=\frac{a\beta+b\alpha}{a+b}\in\mathbb C,\qquad
 \alpha=\gamma+a\frac{P}{D},\quad
 \beta=\gamma-b\frac{P}{D},
\]
where \(P/D=(\alpha-\beta)/(a+b)\) is in lowest terms. Clearing
denominators gives \eqref{eq:class-II}, taking its output constant
to be \(v\) when \(k=1\). The two linear factors are primitive over
\(\mathbb C[x]\), so the remaining factor \(R\) is polynomial.
Evaluating at \(\gamma\) shows that \(RP^{k(a+b)}\) is nonconstant,
since this critical value moves.

Finally let \(r=1\) and \(s\ge2\). Each unordered pair of unequal
entries \(e_i,e_j\) contributes \(e_i+e_j-2\gcd(e_i,e_j)\ge1\)
to \(\Delta_v\). There are at least \(k_v-1\) such pairs. Hence
\[
 d\ge\sum_v\Delta_v\ge\sum_v(k_v-1)
              =(s-1)(d-1)+1\ge d .
\]
Equality requires \(s=2\). In each profile there are exactly two
distinct multiplicities, one occurring only once. For a pair of
unequal entries, the sum of their differences from their gcd is one,
forcing the entries to be \(1,2\). The possible profile lengths
are \(d-1\) and, for odd \(d\), \((d+1)/2\). Since the lengths must
sum to \(d+2\), the possibilities are
\[
\begin{array}{c|cc}
 d & \text{first profile} & \text{second profile}\\ \hline
 4 &(2,1,1)&(2,1,1)\\
 5 &(2,2,1)&(2,1,1,1).
\end{array}
\]

\subsection{Excluding the two remaining profiles}

In both cases the unique critical point \(\gamma\) with moving
value is constant. Thus \(h(x,\gamma)\) is a nonconstant polynomial
in \(x\). We use the fact that a rational function with two distinct
poles cannot become a polynomial on composition with a nonconstant
rational map \(\mathbb P^1\to\mathbb P^1\), since that map is
surjective.

\emph{The quartic.}
Normalize the two constant critical values of \(H\) to \(0,1\) by
an affine output change, and denote the resulting polynomial in
\(z=Y-\gamma\) by \(F\). Then
\[
 F'(z)=Bz(z-a)(z-b),\qquad F(a)=0,\qquad F(b)=1 .
\]
Integrating and using these two values gives
\[
 F(0)=\frac{a^3(2b-a)}{(a+b)(b-a)^3}
     =\frac{t^3(t+2)}{2t+1},\qquad t=\frac{a}{b-a}.
\]
For \(k=1\) the distinguished double roots \(a,b\) belong to
\(\mathbb C(x)\). The right side has poles at \(-1/2\) and
\(\infty\) as a function of \(t\), whereas \(F(0)\) is an affine
function of \(h(x,\gamma)\). This is impossible.

For \(k>1\) the two constant critical values of \(H\) form a
\(\mu_k\)-invariant pair, forcing \(k=2\) and values \(\pm c\)
for some \(c\ne0\). The two distinguished roots are defined over
the quadratic field in \eqref{eq:class-extraction}, whose involution
interchanges them. Hence it sends \(t\) to \(-1-t\), and
\(w=(2t+1)^2\in\mathbb C(x)\). We obtain
\[
 h(x,\gamma)-C=c^2(2F(0)-1)^2
      =c^2\frac{(w^2-6w-3)^2}{64w}.
\]
The poles at \(0,\infty\) in the variable \(w\) again give a
contradiction.

\emph{The quintic.}
The two different profiles must be preserved individually by the
scaling action, so \(k=1\). Normalize the corresponding values to
\(0,1\) in the order displayed above. Translate by the unique simple
root \(\lambda\) over zero, and write the normalized polynomial in
\(z=Y-\lambda\) as
\[
 F(z)=Bz(z^2+uz+v)^2,\qquad 5z^2+3uz+v=5(z-c)(z-e).
\]
Here \(c\) is the critical point over \(1\), and
\(e=\gamma-\lambda\) is the remaining critical point. All the
parameters lie in \(\mathbb C(x)\) by their distinguished roles.
Substituting \(u=-5(c+e)/3\), \(v=5ce\), and \(T=e/c\) gives
\[
 F(e)=\frac{F(e)}{F(c)}=\frac{T^3(5-T)^2}{(5T-1)^2}.
\]
This has poles at \(1/5,\infty\) as a function of \(T\), although
\(F(e)\) is an affine function of the nonconstant polynomial
\(h(x,\gamma)\). This last contradiction completes the proof of
Proposition~\ref{prop:row-classification}.

\section{Grids for a single binomial factor}\label{sec:6}

We first consider a monomial times a power of a binomial. One endpoint
of its Newton segment has two positive coordinates and the other lies
on a coordinate axis. After interchanging the axes if necessary and
discarding a nonzero scalar, we can write the polynomial on the torus as
\begin{equation}\label{eq:single-h}
 h(x,y)=x^{er}y^{b_0}(x^{-r}y^s-c)^e,\qquad b_1=b_0+es>0,
\end{equation}
where \(e,r,b_0\) are positive integers, \(s\) is a nonzero integer and
\(c\in\mathbb C^\times\). The endpoints are \((er,b_0)\) and
\((0,b_1)\), so the expression extends to a polynomial on the affine
plane even when \(s<0\). Multiplication by a nonzero scalar and
invertible affine changes of the two inputs and the output do not
affect the geometric conclusions below.

\begin{prop}\label{prop:single-grid}
Let \(pq>p+q\). On the \(p\times q\) grid with equations
\(h(L,T)=h(R,B)\), consider the open set where the coordinates and
the values of \(h,h_x,h_y\) at every slot are nonzero. Some irreducible
component of this open set dominates the full boundary space. On each
such component, every irreducible component of the geometric generic
boundary fiber is of general type.
\end{prop}

We allow \(h\) to be a proper power. In particular we will estimate
the orders of a differential form on each dominant component separately.

\subsection{The boundary map}
The open set in Proposition~\ref{prop:single-grid} is smooth of dimension
\(pq+p+q\). In the usual order from northwest to southeast the Jacobian
in the successive bottom variables \(B\) is triangular with nonzero
diagonal. To check the rank of the boundary map, put
\(z=x^{-r}y^s\). The logarithmic derivatives are
\begin{equation}\label{eq:single-derivatives}
 A(z)=\frac{xh_x}{h}=\frac{-erc}{z-c},\qquad
 C(z)=\frac{yh_y}{h}=\frac{b_1z-b_0c}{z-c}.
\end{equation}
Thus \(h_x/h_y=(y/x)R(z)\) with \(R(z)=-erc/(b_1z-b_0c)\).
If the quotient separated as a product of functions of \(x\) and \(y\),
its logarithmic derivative in \(x\), multiplied by \(x\), would be
independent of \(y\). This would make \(zR'(z)/R(z)\) constant,
which the displayed formula rules out.

Choose general row values \(x_i\) and column values \(y_j\). The matrix
\(\lambda_{ij}=h_x(x_i,y_j)/h_y(x_i,y_j)\) has no zero entries and has
a nonzero minor of size two, since vanishing of all such minors would
give the separation just excluded. Both grid dimensions are at least
two. At the configuration with each horizontal row constant at \(x_i\)
and each vertical column constant at \(y_j\), hold the left and top
boundary fixed. The increments \(\xi_{ij}=dR-dL\) may be prescribed
freely, since \(dB-dT=-\lambda_{ij}\xi_{ij}\). The right and bottom
variations are therefore the row sums of \(\xi_{ij}\) and the column
sums of \(-\lambda_{ij}\xi_{ij}\), respectively. A dependence would give
\(\alpha_i=\beta_j\lambda_{ij}\) for all \(i,j\), with some coefficient
nonzero. All coefficients would then be nonzero, forcing rank one.
This proves surjectivity onto the exit variations. Since the left and
top entries themselves vary freely, the full boundary map is dominant
on the component through this point.

\subsection{A weighted residue}
Fix a dominant component and a prime divisor \(E\) dominating the
boundary on a smooth relative model as in Section~\ref{sec:3}.
Write \(\nu=\operatorname{ord}_E\) and let \(\Omega\) be the residue
form of the grid equations. At a gate we use subscripts \(\mathrm{in}\)
and \(\mathrm{out}\) for the slots \((L,T)\) and \((R,B)\) even when
we integrate in a different order. Consider the rational top form
\begin{equation}\label{eq:single-form}
 \Phi_0=\Omega
 \prod_{X\ \mathrm{internal\ horizontal}}X^{er-1}
 \prod_{Y\ \mathrm{internal\ vertical}}Y^{b_0-1}
 \prod_{\mathrm{gates}}(z_{\mathrm{in}}-c)^{e-1}.
\end{equation}
Factors depending only on the boundary have order zero along \(E\).

At a slot \((x,y)\) let \(u=-\nu(x)\), \(v=-\nu(y)\) be the pole
weights. Write \(t^+=\max(t,0)\) and set
\begin{equation}\label{eq:single-orders}
 \begin{aligned}
 t&=-ru+sv,\qquad \Delta=\nu(z-c)+t^+,\\
 m&=-\nu(h)=er u+b_0v+e(t^+-\Delta)=b_1v+e(-t)^+-e\Delta .
 \end{aligned}
\end{equation}
Thus \(\Delta\ge0\), and \(\Delta>0\) requires \(t=0\). The two
slots of a gate have the same \(m\). All weights are integers and
all boundary weights vanish.

\begin{lem}\label{lem:single-order}
The form \(\Phi_0\) satisfies
\begin{equation}\label{eq:single-bound}
 2\bigl(1+\nu(\Phi_0)\bigr)\ \ge\ D_0,\qquad
 D_0=\sum_{\mathrm{slots}}(t^++\Delta).
\end{equation}
\end{lem}

\begin{proof}
Put \(\rho=2^n\) and consider a transverse slab of thickness comparable
to \(\rho^{-1}\) near a general point of \(E\). We restrict the grid
integral to the shells
\[
 |x|\asymp\rho^u,\qquad |y|\asymp\rho^v,\qquad
 |z-c|\asymp\rho^{t^+-\Delta},\qquad |h|\asymp\rho^m .
\]
We also impose the sizes prescribed by \(\nu\) for the nonzero
rational functions \(A(z),C(z)\) at each slot. All these restrictions
hold throughout the slab, up to fixed constants independent of \(n\),
after shrinking the transverse chart. Integrating over the entire
smooth grid satisfying the restrictions bounds the contribution of
our slab from above.

Use the order from southwest to northeast, with each gate acting
from \((L,B)\) to \((R,T)\). Since \(h_y(L,T)\ne0\), one can solve
locally for \(T\) in this order. The complex delta kernel of
\(h(L,T)-h(R,B)\), summed over the branches, therefore gives the
squared residue measure as in Section~\ref{sec:3}. Rescale every
coordinate by its shell radius, so the new variables range in fixed
annuli. Let \(K_g\) denote the operator with the restricted delta
kernel in these variables, before including the rescaling factors.
We claim that
\begin{equation}\label{eq:single-schur}
 \|K_g\|_{2\to2}\ll
 \rho^{-2m-2\Delta_{\mathrm{in}}-2\Delta_{\mathrm{out}}}.
\end{equation}
We use Schur's test~\cite{Schur} in its measure form. If a positive
kernel measure has marginals bounded by \(M\,du\) and \(N\,dv\),
Cauchy--Schwarz against that measure bounds the bilinear form by
\(\sqrt{MN}\,\|f\|_2\|g\|_2\). The two integrals in that test each
integrate one variable of each slot, the other variable being fixed.
Solving for a variable contributes the inverse squared modulus of its
derivative, with a bounded number of roots by the degree of \(h\).

If one slot has \(\Delta>0\), both derivatives of \(h\) in its
rescaled coordinates have size \(\asymp\rho^{m+\Delta}\) by
\eqref{eq:single-derivatives}. In either integral solve in that slot.
If \(\Delta'\) denotes the other slot's value, its free variable
ranges over area \(O(\rho^{-2\Delta'})\). This is immediate for
\(\Delta'=0\). Otherwise \(t'=0\) and \(|z'-c|\asymp\rho^{-\Delta'}\),
so the area bound follows by changing variables to the monomial
\(z'\), whose derivative in either rescaled coordinate is bounded
away from zero on the annuli. This gives \eqref{eq:single-schur}
for both integrals.

Suppose now that both values of \(\Delta\) vanish. Divide both slot
functions by \(\rho^m\), extracting \(\rho^{-2m}\) from the kernel.
The magnitudes of the two derivatives of each normalized function
are comparable to \(|A(z)|,|C(z)|\). These are bounded above, and
at least one is bounded away from zero, since
\(sA(z)+rC(z)=rb_1\). If each integration pair has a derivative
bounded away from zero, both normalized Schur integrals are \(O(1)\).

In the remaining case one integration pair has two derivatives tending
to zero. Its vertical derivative belongs to a slot with \(t=0\),
since \(C(z)\) tends to \(b_0\) at zero and to \(b_1\) at infinity.
Let \(\eta\) denote the prescribed size of that derivative. The zero
\(z=b_0c/b_1\) of \(C\) is simple and distinct from \(0,c\).
Consequently, with either variable of this slot fixed, the admissible
area of its partner is \(O(\eta^2)\). In the first integral solve
using the small vertical derivative, at cost \(O(\eta^{-2})\).
In the reverse integral solve in the other slot, whose complementary
derivative is bounded away from zero, and use the area bound
\(O(\eta^2)\) in the first slot. The geometric mean of the two
bounds is \(O(1)\). This proves \eqref{eq:single-schur} in all cases.

It remains to account for the weights in \eqref{eq:single-form}.
Rescaling in \(L^2\) supplies one radius per variable at a gate.
Split the squared modulus of each internal edge factor equally
between its two incident gates. Together these changes contribute
a power of \(\rho\) with exponent \(\sum_{\mathrm{two\ slots}}(er u+b_0v)\).
The input factor contributes \(2(e-1)(t_{\mathrm{in}}^+-\Delta_{\mathrm{in}})\).
Using \eqref{eq:single-orders} in \eqref{eq:single-schur}, the
resulting gate norm is \(O(\rho^{-d_g})\), where
\[
 d_g=(2-e)t_{\mathrm{in}}^++e t_{\mathrm{out}}^+
       +e\Delta_{\mathrm{in}}+(2-e)\Delta_{\mathrm{out}} .
\]
Every internal edge occurs once in an input slot and once in an
output slot. Thus the sums of \(er u+b_0v\) over the two types of
slots agree. Equality of the levels gives
\[
 \sum_g(t_{\mathrm{in}}^+-t_{\mathrm{out}}^+)
   =\sum_g(\Delta_{\mathrm{in}}-\Delta_{\mathrm{out}}),
 \qquad \sum_g d_g=D_0 .
\]
Multiplying the operator bounds along the sweep gives squared
volume \(O(\rho^{-D_0})\), since the boundary indicators have bounded
norms. The transverse lower bound is
\(\gg\rho^{-2(1+\nu(\Phi_0))}\), proving \eqref{eq:single-bound}.
\end{proof}

\subsection{Divisors of small total cost}
Assign each slot the \emph{cost} \(t^++\Delta\) and each gate the sum
of its two slot costs. Call a slot or gate \emph{free} if its cost is
zero. A gate is \emph{active} if at least one incident edge has
nonzero weight.

\begin{lem}\label{lem:single-small}
Suppose some edge weight is nonzero and \(D_0\le2\). Then \(D_0=2\).
If \(s>0\), all vertical weights are nonpositive. If \(s<0\), all
horizontal weights are nonpositive.
\end{lem}

\begin{proof}
\emph{Case \(s>0\).}
Use the southwest to northeast order. Introduce the edge quantities
\(X=ru\), \(Y=-b_0v/e\) and put \(\lambda=se/b_0>0\).
At a free gate, \eqref{eq:single-orders} gives
\begin{equation}\label{eq:single-flow}
 X_L+Y_B=X_R+Y_T,\qquad
 X_L+\lambda Y_T\ge0,\qquad X_R+\lambda Y_B\ge0 .
\end{equation}
Thus zero incoming weights force zero outgoing weights, and conversely.
Moreover, a gate with one negative incoming quantity and the other
zero cannot be free, since the inequalities would give nonnegative
outputs with negative sum.

Order the diagonals so that a step north or east advances by one.
The first and last diagonals containing active gates are distinct,
since a nonzero edge is internal and joins successive diagonals.
On each of these two diagonals every active gate has positive cost,
by the zero propagation just proved. Hence \(D_0=2\), there is a
unique active gate on each extreme diagonal, each of cost one, and
all other gates are free.

At the first active gate \(u_L=v_B=0\), so \(t_{\mathrm{in}}=sv_T\)
and \(t_{\mathrm{out}}=-ru_R\). The possibilities for \((v_T,u_R)\)
are
\[
\begin{array}{ccl}
 v_T>0 & u_R>0 & sv_T=1,\quad b_1v_T=er u_R,\\
 v_T=0 & u_R<0 & -ru_R=1,\\
 v_T<0 & u_R=0 & \Delta_{\mathrm{out}}=1,\quad b_0v_T=-e .
\end{array}
\]
Indeed, one of the two positive parts or the two values of \(\Delta\)
must equal one. Formula~\eqref{eq:single-orders} gives the three rows
above, while \(\Delta_{\mathrm{in}}=1\) would give \(v_T=0\) and
\(m=-e\), incompatible with the free output slot.

In the first row the negative quantity \(Y_T\) must enter the terminal
gate, because its companion input is zero. The positive quantity
\(X_R\) then enters a distinct gate on the last active diagonal, a
contradiction. In the second row \(X_R=-1\) must likewise enter
the terminal gate, and this is the only nonzero edge.

In the third row the sole nonzero quantity entering the next diagonal
is \(Y_T=1\). As long as the next gate is free, its outgoing quantities
sum to one and are integers, since \(X_R\) is integral. If one were
negative it would have to enter the terminal gate, while the other
would enter a distinct active gate on the same diagonal. Here all
other gates on the preceding diagonal propagate zeros by
\eqref{eq:single-flow}, and no nonzero edge can exit the grid.
Consequently exactly one unit continues until it reaches the terminal
gate. In every possible case \(Y\ge0\) on the vertical edges, as claimed.

\medskip
\noindent\emph{Case \(s<0\).}
Now put \(X=ru\), \(Y=b_0v/e\), and \(\theta=-se/b_0\in(0,1)\).
At each slot we have
\begin{equation}\label{eq:single-negative}
 t=-X-\theta Y,\qquad
 m/e=\max\{X+Y,(1-\theta)Y\}-\Delta .
\end{equation}
Call a column active if it contains an active gate. In a free column
with zero horizontal weights on its left, every gate satisfies
\[
 Y_T\ge0,\qquad (1-\theta)Y_B\le X_R+Y_B=Y_T .
\]
Starting with the top boundary and using the bottom boundary as well,
we get \(Y=0\) throughout the column and then \(X_R=0\) everywhere.
The reversed statement follows by rotating the grid by half a turn.
Hence the first and last active columns each have positive cost.

If there is only one active column, all horizontal weights vanish.
At the first gate with \(Y_T=0\) and \(Y_B\ne0\), a positive \(Y_B\)
would give a positive output value of \(m\) and a nonpositive input
value. A negative \(Y_B\) gives \(t_{\mathrm{out}}^+\ge1\) and a
negative output value of \(m\), forcing \(\Delta_{\mathrm{in}}\ge1\).
The same vertical edge gives positive cost at the next gate, so this
case would require \(D_0\ge3\).

We therefore have two distinct extreme active columns of cost one
each, and \(D_0=2\). In the first active column all vertical
quantities \(Y\) are nonnegative. Indeed, a negative \(Y_T\) would
give \(t_{\mathrm{in}}>0\) and \(m<0\), since \(X_L=0\).
This would spend the column's unit of cost, leaving a free output
slot. By \eqref{eq:single-negative} we would have
\((1-\theta)Y_B\le m/e<0\). This either contradicts the bottom
boundary or forces positive cost at the next gate.

Read this column from the top and let \(i\) be the first row with
a nonzero outgoing weight. At this gate \(X_L=Y_T=0\).
If the gate were free, the preceding inequality with \(m=0\)
would give \(Y_B=0\) and then \(X_R=0\). A unit of cost at the input
would instead force \(m<0\), again impossible with a free output.
Thus the output has cost one and \(m=0\). The two possibilities are
\[
\begin{array}{ll}
 t_{\mathrm{out}}=1 &\Longrightarrow\quad Y_B=0,\quad X_R=-1,\\
 \Delta_{\mathrm{out}}=1 &\Longrightarrow\quad (1-\theta)Y_B=1,\quad X_R=-\theta Y_B .
\end{array}
\]
In both cases the first nonzero outgoing horizontal quantity is
negative, on the unique row of positive cost.

The next column must incur positive cost at or above row \(i\).
Otherwise its incoming horizontal weights above row \(i\) are
zero, and iterating \((1-\theta)Y_B\le Y_T\) from the top gives
\(Y_T\le0\) in row \(i\). But there \(X_L<0\), so that
\(t_{\mathrm{in}}>0\). Hence this next column is already the last
active column. Applying the preceding argument in reverse shows
that its last nonzero incoming horizontal quantity occurs on its
unique row \(j\) of positive cost. The shared horizontal edge list
gives \(j\ge i\), while the location of the cost gives \(j\le i\).
The sole nonzero horizontal weight is therefore negative.
\end{proof}

\subsection{Completion of the general type argument}
\begin{proof}[Proof of Proposition~\ref{prop:single-grid}]
Boundary dominance was proved above. If \(D_0>0\), integrality
and Lemma~\ref{lem:single-order} give \(\nu(\Phi_0)\ge0\), with
strict inequality for \(D_0\ge3\). If \(D_0=0\), all edge weights
vanish by Lemma~\ref{lem:single-small}, and every \(\Delta\) is
zero. The coordinates and all levels thus extend as units near the
generic point of \(E\). Although a partial derivative may vanish at
its image, \eqref{eq:single-derivatives} precludes simultaneous
vanishing of both partials at a slot. In the northwest to southeast
order one can therefore choose an outgoing variable with nonzero
derivative at each gate. The corresponding triangular minor is
invertible, so the grid is smooth there and its residue regular.
The coordinate map is defined near the generic point of \(E\),
and pulling back \eqref{eq:single-form} gives \(\nu(\Phi_0)\ge0\).

For \(s>0\) take all vertical coordinates as generators, and for
\(s<0\) take all horizontal coordinates. By
Lemma~\ref{lem:single-small} any pole of a chosen coordinate forces
\(D_0\ge3\), hence strict positivity of the order of \(\Phi_0\).
On the geometric generic boundary fiber the chosen coordinates
recover the others up to finitely many choices. With the vertical
coordinates given, one solves along each row from the left using
\(h_x(R,B)\ne0\). With the horizontal coordinates given, one solves
down each column using \(h_y(R,B)\ne0\). Thus the chosen functions
have full transcendence degree on every component. Applying the
pluricanonical criterion of Section~\ref{sec:3} proves the assertion.
\end{proof}

\section{Grids with two binomial factors}\label{sec:7}

A second family of limits has two distinct binomial factors. Their
multiplicities may have a common divisor, in which case the grid can
have several components. We shall construct a bicanonical form on
each component and use the common values at the gates to obtain a
generically finite pluricanonical map.

\subsection{The grid and its boundary}

Let \(r,m_1,m_2\) be positive integers, put \(d=m_1+m_2\), and take
distinct \(\gamma_1,\gamma_2\in\mathbb C^\times\). Consider the two
families
\begin{equation}\label{eq:double-families}
\begin{aligned}
 h(x,y)&=x^a\prod_{i=1}^2(y-\gamma_i x^r)^{m_i}
                &&(a\ge 0),\\
 h(x,y)&=x^a\prod_{i=1}^2(x^r y-\gamma_i)^{m_i}
                &&(a>0),
\end{aligned}
\end{equation}
where \(a\) is integral. On the torus, after multiplying by a nonzero
constant, we can write either polynomial as
\begin{equation}\label{eq:double-normal}
 h=x^a y^b P(z),\qquad z=x^r y^s,\qquad
 P(z)=\prod_{i=1}^2(z-c_i)^{m_i}.
\end{equation}
Here \((b,s)=(d,-1)\) and \(c_i=\gamma_i^{-1}\) in the first family,
while \((b,s)=(0,1)\) and \(c_i=\gamma_i\) in the second.
In particular \(as-br\ne0\).

On a \(p\times q\) rectangular grid write \(X\) for a horizontal
coordinate and \(Y\) for a vertical coordinate. At gate \(g\) impose
\begin{equation}\label{eq:double-gates}
 F_g=h(L,T)-\kappa_g h(R,B)=0,\qquad \kappa_g\in\mathbb C^\times,
\end{equation}
and write \(H_g=h(L,T)\) for the level. As in
Section~\ref{sec:3}, the two slots of a gate are \((L,T)\) and
\((R,B)\). Let \(\mathcal U\) denote the open set where all edge
coordinates are nonzero and \(h,h_x,h_y\) are nonzero at every slot.
The Jacobian with respect to the successive bottom coordinates \(B\)
in a northwest-to-southeast ordering is triangular with nonzero
diagonal. Thus \(\mathcal U\) is smooth of dimension \(pq+p+q\).

\begin{prop}\label{prop:double-grid}
Let \(V\) be an irreducible component of \(\mathcal U\), and let
\(S\) be the closure of its image under the projection to the exterior
coordinates. Every positive-dimensional component of the geometric
generic fiber of \(V\to S\) is of general type.

Suppose in addition that \(p,q\ge2\) and all \(\kappa_g=1\).
If \(m_1\ne m_2\), or if either of the exponent vectors
\[
 (a,b),\qquad (a+rd,b+sd)
\]
has both entries positive, then some component of \(\mathcal U\)
dominates the full boundary space \(\mathbb A^{2p+2q}\).
\end{prop}

We prove the dominance assertion first. Logarithmic differentiation
of \eqref{eq:double-normal} gives
\[
 \frac{h_x}{h_y}=\frac{y}{x}R(z),\qquad
 R(z)=\frac{a+rD(z)}{b+sD(z)},\qquad
 D(z)=\frac{zP'(z)}{P(z)}.
\]
The rational function \(R\) is nonconstant since \(as-br\ne0\).
If \(h_x/h_y\) were a product of a function of \(x\) and a function
of \(y\), its logarithmic derivative with respect to \(x\), multiplied
by \(x\), would depend only on \(x\). Varying \(y\) would then show
that \(zR'(z)/R(z)\) is constant. It follows that \(R(z)=Cz^k\)
for some \(C\ne0\) and \(k\in\mathbb Z\setminus\{0\}\).
A positive pair of entries at either endpoint would give a finite
nonzero limit of \(R\) at zero or infinity, which excludes this
possibility. Moreover, if \(R(z)=Cz^k\), then
\[
 D(z)=\frac{bCz^k-a}{r-sCz^k}.
\]
At any nonzero pole \(\zeta\) the residue divided by \(\zeta\)
is \((as-br)/(skr)\). For \(zP'/P\) these two ratios are
\(m_1\) and \(m_2\), so unequal multiplicities also exclude separation.

Consequently for general \(x_1,\ldots,x_p\) and \(y_1,\ldots,y_q\)
the matrix \(A_{ij}=h_x(x_i,y_j)/h_y(x_i,y_j)\) has nonzero entries
and a nonzero \(2\times2\) minor. Set each horizontal coordinate in
row \(i\) equal to \(x_i\), and each vertical coordinate in column
\(j\) equal to \(y_j\). This gives a point of \(\mathcal U\) when
all \(\kappa_g=1\). With the left and top boundary fixed, we may
prescribe the horizontal increments \(\delta_{ij}=dR-dL\)
independently, since \(dB-dT=-A_{ij}\delta_{ij}\).
The right and bottom boundary variations are
\[
       \sum_j\delta_{ij},\qquad -\sum_i A_{ij}\delta_{ij}.
\]
A linear relation would give \(\alpha_i=\beta_j A_{ij}\) for every
\(i,j\). A nontrivial one would force \(A\) to have rank one.
The left and top boundary variations are themselves free, so the
full boundary differential is surjective, as required.

\subsection{A bicanonical form}

Fix \(V\) and \(S\) as in the proposition. Set
\[
 w_x=a+r,\qquad w_y=b+s,\qquad
 Q(z)=\prod_{i=1}^2(z-c_i)^{m_i-1}.
\]
Both \(w_x\) and \(w_y\) are positive. Let
\(\Omega=(\bigwedge_e dZ_e)/(\bigwedge_g dF_g)\) be the residue
form, where \(Z_e\) runs over the edge coordinates. It is a
nowhere-vanishing top form on \(\mathcal U\). We use the rational
bicanonical form
\begin{equation}\label{eq:double-form}
 \Phi=\Omega^{\otimes2}
 \left(\prod_{X\ \mathrm{internal}}X^{2w_x-2}\right)
 \left(\prod_{Y\ \mathrm{internal}}Y^{2w_y-2}\right)
 \prod_{\mathrm{slots}} Q(z).
\end{equation}
The last factor compensates for the loss of rank at a multiple root of
\(P\).

Take a smooth projective model relative to \(S\) as in
Section~\ref{sec:3}, and let \(E\) be a prime divisor dominating
\(S\). At a slot \((x,y)\) write
\(u=-\operatorname{ord}_E x\), \(v=-\operatorname{ord}_E y\), and put
\begin{equation}\label{eq:double-weights}
\begin{aligned}
 t&=ru+sv, & t^+&=\max(t,0), & M&=au+bv+dt^+,\\
 \Delta_i&=\operatorname{ord}_E(z-c_i)+t^+,
 &\Delta&=\Delta_1+\Delta_2 .
\end{aligned}
\end{equation}
Every \(\Delta_i\) is nonnegative. A positive \(\Delta_i\) requires
\(t=0\), and at most one of the two can be positive. The pole order
of the slot value \(h\) is \(M-\sum_i m_i\Delta_i\). By
\eqref{eq:double-gates} this order is the same in the two slots of
each gate. Every exterior coordinate has weight zero.

\begin{lem}\label{lem:double-variation}
For \(D_E=\sum_{\mathrm{slots}} |t|\) we have
\begin{equation}\label{eq:double-order}
                 \operatorname{ord}_E\Phi+2\ge D_E .
\end{equation}
\end{lem}

\begin{proof}
At a general point of \(E\), take a transverse parameter \(\tau\).
On the slab \(2^{-n-1}<|\tau|<2^{-n}\), keeping the remaining
parameters in a fixed small polydisc, the measure associated to
\(\Phi\) is bounded below in total mass by
\[
              c\,2^{-n(\operatorname{ord}_E\Phi+2)}
\]
with \(c>0\). Here the measure of
\(f(dz_1\wedge\cdots\wedge dz_k)^{\otimes 2}\) is
\(|f|\prod_j dA(z_j)\), with \(dA\) planar area.
For the upper bound impose at every slot the restrictions
\begin{equation}\label{eq:double-shells}
 |x|\asymp 2^{nu},\qquad |y|\asymp 2^{nv},\qquad
 |z-c_i|\asymp 2^{n(t^+-\Delta_i)}\quad (i=1,2).
\end{equation}
The constants can be chosen independently of \(n\) so as to include
the slab up to a set of measure zero. This follows by expressing
each of the finitely many functions as a power of \(\tau\) times a
unit.

By the residue formula of Section~\ref{sec:3}, the integral over
the entire chart with these restrictions bounds the slab mass from
above. It uses a factor \(\delta_{\mathbb C}(F_g)\) at each gate
and the absolute values of all the scalar factors in
\eqref{eq:double-form}. Solving for a bottom coordinate \(B\)
contributes the inverse squared modulus of the corresponding
derivative, summed over the simple inverse branches. We apply the
gate operators successively from \((L,T)\) to \((R,B)\), acting by
the identity on the other coordinates of the cut. Their \(L^2\)
norms multiply to give an upper bound for the norm of the composition.
The initial and final indicator functions have bounded \(L^2\) norms
since the exterior weights vanish.

Use the unitary changes of variables on the input and output spaces
given at each slot by \(x=2^{nu}\xi,\ y=2^{nv}\eta\). Thus \(\xi,\eta\)
lie in fixed bounded annuli separated from zero. Each variable
contributes one factor of its radius to the transformed kernel.
Split the internal edge factors of \eqref{eq:double-form} equally
between the two incident gates. The combined factor at a slot, apart
from \(|Q(z)|\), is then bounded by a constant times
\begin{equation}\label{eq:double-scaling}
             2^{n(w_xu+w_yv)}=2^{n(au+bv+t)} .
\end{equation}
The same estimate holds at exterior edges because their radii are
bounded above and below.

We claim that on the annuli subject to \eqref{eq:double-shells},
the pushforward of
\[
    2^{-2n(d-2)t^+}|Q(z)|^2\,dA(\xi)\,dA(\eta)
\]
by \(f_n(\xi,\eta)=2^{-nM}h(2^{nu}\xi,2^{nv}\eta)\) has uniformly
bounded density with respect to area. To prove the claim, put
\(q_n=2^{-n(d-2)t^+}|Q(z)|\).
If \(\Delta=0\), then \(|f_n|\asymp1\) and \(q_n\ll1\).
The identity
\begin{equation}\label{eq:double-euler}
                  s x h_x-r y h_y=(as-br)h
\end{equation}
holds also for \(f_n\) in the scaled coordinates. Hence at least
one of the two derivatives of \(f_n\) is bounded below in modulus.
If \(\Delta_i>0\), we have \(t=0\), and
\(z=\xi^r\eta^s\) has both derivatives bounded away from zero.
Writing \(f_n\) as \((z-c_i)^{m_i}\) times a factor bounded away
from zero with bounded first derivatives gives, for large \(n\),
\[
  |\partial_\xi f_n|\asymp |\partial_\eta f_n|
      \asymp 2^{-n(m_i-1)\Delta_i}\asymp q_n .
\]
In either case we can partition the slot into two measurable pieces
on each of which \(q_n\) is controlled by the modulus of the chosen
derivative. Hold the other coordinate fixed and apply the area
formula in the chosen variable. The multiplicity is at most the
degree of \(h\), and integration in the remaining variable is over
a bounded annulus. This proves the claim.

For an area function \(G\), the resulting estimate in the original
target coordinate is
\[
 \big\|\,|Q(z)|\,G(2^{nM}f_n)\big\|_{L^2(dA(\xi)dA(\eta))}
       \ll 2^{n((d-2)t^+-M)}\|G\|_{L^2(dA)},
\]
with the domain restricted as above. The same bound holds for the
adjoint, the weighted pushforward to the level variable. A factor
\(\kappa_g\) in that variable changes only the implied constant.
Factoring the gate operator through the common level multiplies the
bounds for its two slots. Including \eqref{eq:double-scaling}, the
exponent at each slot is
\[
       au+bv+t+(d-2)t^+-M=t-2t^+=-|t|.
\]
Thus the integral is \(O(2^{-nD_E})\). Comparison with the lower
bound as \(n\to\infty\) gives \eqref{eq:double-order}.
\end{proof}

\subsection{Small variation and the gate levels}

Join \(L\) to \(T\) and \(B\) to \(R\) at each gate. Following
horizontal edges east and vertical edges north gives a decomposition
into paths with both ends on the exterior. No path revisits a gate,
since each step advances east or north. In particular the two slots
of a single gate lie on different paths. Assign the value \(ru\) to
each horizontal edge and \(-sv\) to each vertical edge. Then \(D_E\)
is the sum of the total variations of these integer sequences along
the paths. Each starts and ends at zero, so \(D_E\) is even.

\begin{lem}\label{lem:double-regular}
The form \(\Phi\) has nonnegative order along \(E\), and its order
is positive if some \(H_g\) has a pole there.
\end{lem}
\begin{proof}
For \(D_E\ge4\) the order is at least two by
\eqref{eq:double-order}. For \(D_E=2\) it is nonnegative, and
all edges of nonzero weight lie on a single path. Each gate has a
slot off this path, with both weights zero. Its value has no pole,
and therefore neither does \(H_g\).

Suppose now that \(D_E=0\). All edge weights vanish, so again
there is no pole of any \(H_g\). If also every \(\Delta_i\) vanishes,
all coordinates and all levels are finite and nonzero at the generic
point of \(E\). By \eqref{eq:double-euler}, at least one partial
derivative in each outgoing pair is nonzero there. Solving
successively for such a variable at each gate shows that the grid
is smooth at the image of this point. The residue and the factors
in \eqref{eq:double-form} are regular on this enlarged open set.
Their pullbacks are regular along \(E\).

It remains to consider \(D_E=0\) when some slot has \(\Delta>0\).
At any such gate the level vanishes along \(E\), so both slots have
positive \(\Delta\). In the forward order let \(g_1,g_2\) be the
first and last of these gates, possibly the same. Denote by
\(\Delta_{\rm in}\) the value of \(\Delta\) at the input of \(g_1\)
and by \(\Delta_{\rm out}\) its value at the output of \(g_2\).

Before \(g_1\), the forward operators have bounded \(L^\infty\)
norms. Indeed the levels stay away from zero, the weights are
bounded, and \eqref{eq:double-euler} supplies a derivative bounded
away from zero for the incoming slot, so the area formula bounds
the integral over that slot uniformly. Propagate the initial
indicator to the cut just before \(g_1\) and restrict it to the
input condition in \eqref{eq:double-shells}. For one slot coordinate
fixed, the other has allowed area
\(O(2^{-2n\Delta_{\rm in}})\), since \(x^r y^s\) has nonvanishing
partial derivatives on the fixed annuli and bounded multiplicity in
each variable. All remaining variables range over bounded sets.
The restricted cut function therefore has \(L^2\) norm
\(O(2^{-n\Delta_{\rm in}})\).

Apply the adjoints backwards from the final indicator up to the
output cut of \(g_2\). The same argument with the output restriction
gives \(L^2\) norm \(O(2^{-n\Delta_{\rm out}})\). All intervening
operators, including those at \(g_1,g_2\), have bounded \(L^2\) norm
by the proof of Lemma~\ref{lem:double-variation}. The integral is
therefore \(O(2^{-n(\Delta_{\rm in}+\Delta_{\rm out})})\), even if
\(g_1=g_2\). Comparing with the slab lower bound yields
\[
      \operatorname{ord}_E\Phi+2
               \ge \Delta_{\rm in}+\Delta_{\rm out}\ge2 .
\]
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:double-grid}]
The gate levels and boundary coordinates together determine the grid
up to finitely many choices. Indeed, starting at the exterior end of
each path, the known coordinate of a slot and its level give a
polynomial equation for the next coordinate. On the chart this
equation has nonzero derivative in the unknown coordinate, and its
degree is at most \(\deg h\). When using the output slot, take the
level to be \(H_g/\kappa_g\). Thus the edge coordinates are algebraic
over the field generated by the boundary and all \(H_g\).

Resolve a projective closure over \(S\) and shrink \(S\) to a smooth
open set over which the morphism is smooth. We may discard the images
of vertical divisors in the supports of the divisors of \(\Phi\) and
the \(H_g\), and choose a nowhere-vanishing top form on this open
set. By Lemma~\ref{lem:double-regular}, \(\Phi\) is regular in
codimension one, hence regular on the smooth total space. The finitely
many polar divisors of the \(H_g\) are all zeros of \(\Phi\).
Consequently, for sufficiently large \(N\), the sections
\[
                     \Phi^{\otimes N},\qquad
                     H_g\Phi^{\otimes N}\quad(g\text{ a gate})
\]
are regular. Divide by the pullback of the \(2N\)-th tensor power of
the base form and restrict to the geometric generic fiber. On every
component the first section is nonzero and the ratios recover the
levels. The resulting pluricanonical map is generically finite, which
proves the general-type assertion.
\end{proof}

For the equality grid, separate invertible affine changes of the two
inputs and an invertible affine change of the output preserve the
conclusion by isomorphism. If the polynomial is a power, one can
either keep the power or factor each equality into equations with a
root of unity as multiplier. The argument for general type applies
on every component of the indicated open set in either description.

\section{Completion of the proof}\label{sec:8}
\begin{proof}[Proof of Theorem~\ref{main}]
Return to the geometric generic \(h\) of the assumed counterexample sequence.
Proposition~\ref{prop:alternating} and the counting criterion exclude the case in
which both reduced partial derivatives have a mixed factor. The reduced partials
are \(h_x/\gcd(h_x,h_y)\) and \(h_y/\gcd(h_x,h_y)\). After transposing if
necessary, suppose the reduced \(y\)-partial has no mixed factor. A nonconstant
critical point \(\gamma\) of \(h(x,Y)\) with moving critical value would give such
a mixed factor. Indeed
\[
         (h(x,\gamma))'=h_x(x,\gamma)
\]
is nonzero in the algebraic function field, since its constant field is
algebraically closed and the characteristic is zero. By Lemma~\ref{lem:row-genus}
the generic row collision curve has a
component of genus at most one. Proposition~\ref{prop:row-classification}
therefore gives \eqref{eq:class-I} or \eqref{eq:class-II}.

Fix a square network of size \(k_0\times k_0\), with \(k_0>4/\eta\). Then
\(m=k_0^2,\ P=2k_0\) and \(m\eta>P\). We will use two kinds of limiting
polynomials, up to nonzero scalar multiples,
\[
 \begin{aligned}
 H_1(X,Y)&=X^\ell(Y-uX^p)^M,\\
 H_2(X,Y)&=X^\ell(Y-uX^p)^M(Y-vX^p)^N .
 \end{aligned}
\]
Here \(p\) is a nonzero integer, \(u,v\) are distinct and nonzero, and \(M,N\) are
positive integers. For \(H_1\) we require \(\ell>0,\ \ell+pM>0\). For \(H_2\) we
have \(\ell\ge0,\ \ell+p(M+N)>0\) and \(M\ne N\). These conditions make the
expressions polynomials even for negative \(p\).

Up to a scalar, \(H_1\) is \eqref{eq:single-h} with
\(x=Y,\ y=X,\ r=1,\ s=p,\ b_0=\ell,\ e=M,\ c=u^{-1}\). Transposing the square grid exchanges the two coordinate types. The second case is \eqref{eq:double-families}, after rewriting for \(p<0\) as
\[
 X^{\ell+p(M+N)}(X^{-p}Y-u)^M(X^{-p}Y-v)^N .
\]
Thus, by Propositions~\ref{prop:single-grid} and~\ref{prop:double-grid}, each
limiting grid has a component dominant over the full boundary with geometric
generic fibers of general type. These statements apply even when the limit is a
perfect power. On the smooth chart the boundary differential has full rank
generically, which is equivalent to full equation rank in the internal variables.
Consequently Lemma~\ref{specialization} applies to either degeneration.

\subsection*{The first family, \texorpdfstring{\eqref{eq:class-I}}{(I)}}

Make the finite substitution \(T=Q(y)\) in the vertical variables for the
geometric calculation. Write the polynomial in \(x,T\) as
\[
              f=C+F(x)(T+g(x))^k,\qquad F=A U^k,\quad g=V/U .
\]
It is polynomial and indecomposable, since a decomposition would give one for
\(h\) by substitution. The function \(g\) is nonconstant, since a constant gives
the multiplicative alternative. Also \(F\) is nonconstant, since otherwise the
coefficient of \(T^{k-1}\) shows that \(g\) is polynomial, giving the additive
alternative.

For \(k>1\), choose a root \(\alpha\) of \(F\) of multiplicity \(\ell\) not
divisible by \(k\). If none existed \(F\) would be a \(k\)-th power, and
\(F^{1/k}(T+g)\) would be a polynomial by normality, contradicting
indecomposability. Set \(\beta=0\) if \(g\) has a pole at \(\alpha\), and
\(\beta=-g(\alpha)\) otherwise. Put \(p=\operatorname{ord}_\alpha(g+\beta)\ne0\).
In the coordinates
\[
                   x=\alpha+tX,\qquad T=\beta+t^pY
\]
the lowest \(t\)-order of \(f-C\) is \(\ell+kp\), and that coefficient is a
nonzero scalar times \(X^\ell(Y-uX^p)^k\) for some \(u\ne0\). The value of \(f-C\)
at \(T=\beta\) is a nonzero polynomial in \(x\), so \(\ell+kp\ge0\), with equality
excluded by the choice of \(\ell\). The expansion follows by taking leading terms
of \(F\) and \(g+\beta\) at \(\alpha\), or equivalently expanding the polynomial
coefficients of \(f\).

For \(k=1\), write \(f=C+F(x)T+q(x)\) with \(q=Fg\) polynomial. Here \(q\) cannot
be affine in \(F\), since that gives the multiplicative alternative after an
output translation. Choose any root \(\alpha\) of \(F\), of order \(\ell>0\).
Choose \(\beta\) to cancel the coefficient of \((x-\alpha)^\ell\) in \(q+\beta
F\). The first nonzero order \(c\) of \(q+\beta F-q(\alpha)\) is positive and
different from \(\ell\). In the same coordinates with \(p=c-\ell\) the coefficient
of the lowest power \(t^c\) of \(f-C-q(\alpha)\) is a nonzero scalar times
\(X^\ell(Y-uX^p)\). Again this is \(H_1\).

Perform these changes on every coordinate of the appropriate type including all
exterior ones. Subtracting equal constants and dividing each equation by the
common lowest power of \(t\) gives a regular family with the claimed special
equations. For \(t\ne0\) all transformations are invertible.
Lemma~\ref{specialization} now gives dominance and general type for the grid of
\(f\).

To return to \(h\), the maps \(y\mapsto Q(y)\) on the vertical edges are finite
flat surjections, as are their products. The unpinned grid for \(h\) is the base
change of the grid for \(f\) along this map of edge spaces. More explicitly, first
base change just the vertical boundary coordinates, then adjoin roots of
\(Q(y)-T\) for each internal vertical coordinate. This last map is finite free and
surjective by the monic equations after normalization. The original exterior
values therefore remain independent parameters. After generic boundary fixing,
every component dominates a component downstairs by flatness, and has the same
dimension. It is of general type by pullback of pluricanonical sections along a
generically finite dominant map of smooth projective models after resolution in
characteristic zero. The substitution has been used only for geometry. The field
of points for the arithmetic step is unchanged.

\subsection*{The second family, \texorpdfstring{\eqref{eq:class-II}}{(II)}}

Translate by \(\gamma\) in the vertical coordinate. With \(M=ka,\ N=kb,\
\lambda=M+N\) and \(g=P/D\), write
\[
        h-C=F(x)(y-a g(x))^M(y+b g(x))^N,\qquad F=R D^\lambda .
\]
Here \(a\ne b\) by coprimality and \(a+b\ge3\). The rational function \(g\) is
nonconstant, since otherwise \(h\) is of multiplicative type. The polynomial
\(Fg^\lambda=RP^\lambda\) is nonconstant by
Proposition~\ref{prop:row-classification}.

Put \(\ell=\deg F,\ p=\deg P-\deg D\). If \(p\ne0\), set \(x=t^{-1}X,\ y=t^{-p}Y\)
and multiply \(h-C\) by \(t^{\ell+\lambda p}\). Its limit is a nonzero scalar
times \(H_2\) with \(u=a c,\ v=-b c\), where \(c\) is the ratio of the leading
coefficients of \(P,D\). We have \(\ell+\lambda p=\deg(RP^\lambda)>0\).

If \(p=0\), expand \(g(x)=g_\infty+c x^{-j}+\cdots\) at infinity. Here \(g_\infty
c\ne0\) and \(1\le j\le\deg D\) by taking the degree of \(P-g_\infty D\). Set
\(x=t^{-1}X,\ y=a g_\infty+t^jY\). The second factor tends to the nonzero constant
\((a+b)g_\infty\) before taking its power. Multiplication of \(h-C\) by
\(t^{\ell-jM}\) gives a nonzero scalar times \(X^\ell(Y-a cX^{-j})^M\) in the
limit. Since
\[
                    \ell-jM\ge N\deg D>0 ,
\]
this is \(H_1\). In both cases the transformed equations are Laurent polynomials
in \(t\) with no negative powers after the indicated normalization, as can also be
seen from the original factors involving \(P,D\).

In both families the original grid therefore satisfies the hypotheses
of Proposition~\ref{count}. Since \(m\eta>P\), this contradicts the
assumed sequence of small images.
\end{proof}

\subsection*{Acknowledgment}
OpenAI Codex was used to develop the proposed arguments, prepare
the manuscript and check references.


\begin{thebibliography}{99}

\bibitem{AV}
D.~Abramovich and J.~F. Voloch,
\href{https://nyjm.albany.edu/j/1996/Abramovich-Voloch.pdf}{\emph{Lang's conjectures, fibered powers, and uniformity}},
New York J. Math. \textbf{2} (1996), 20--34.

\bibitem{coupling}
L.~Alp\"oge, Anonymous, and Claude,
\emph{Erd\H{o}s--Szemer\'edi}, Project 03, 2026.
\href{https://math.mit.edu/~drew/alpoge-anon-claude/source/index.html}{Lean source archive}, directory
\nolinkurl{Arithmetic/project-03/src/P/}, files
\texttt{M77800.lean}, lines 25--35, and \texttt{M46938.lean}, lines 12--15.
See also A.~V. Sutherland's
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-03/index.html\#ErdosSzemerediProved}{verification report}.

\bibitem{UBL}
L.~Alp\"oge, Anonymous, and Claude,
\emph{Uniform Bombieri--Lang}, Project 04, 2026.
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-04/logs/UniformBombieriLang.lean}{\texttt{UniformBombieriLang.lean}},
lines 19--24, 42--48, 66--74, 86--92 and 99--100.
See A.~V. Sutherland's
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-04/index.html\#UniformBombieriLangProved}{verification report},
declaration \texttt{w823025.w765667}.

\bibitem{AD}
T.~T.~H. An and N.~T.~N. Diep,
\href{https://arxiv.org/abs/1409.2216}{\emph{Genus one factors of curves defined by separated variable polynomials}},
J. Number Theory \textbf{133} (2013), 2616--2634.

\bibitem{AZ}
R.~M. Avanzi and U.~M. Zannier,
\href{https://www.impan.pl/shop/publication/transaction/download/product/82363}{\emph{Genus one curves defined by separated variable polynomials and a polynomial Pell equation}},
Acta Arith. \textbf{99} (2001), 227--256.

\bibitem{BT}
Y.~F. Bilu and R.~F. Tichy,
\href{https://matwbn.icm.edu.pl/ksiazki/aa/aa95/aa9534.pdf}{\emph{The Diophantine equation \(f(x)=g(y)\)}},
Acta Arith. \textbf{95} (2000), 261--288.

\bibitem{BDN}
A.~Bodin, P.~D\`ebes, and S.~Najib,
\href{https://pro.univ-lille.fr/fileadmin/user_upload/pages_pros/pierre_debes/A46-BDN1IrredHyper.pdf}{\emph{Irreducibility of hypersurfaces}},
Comm. Algebra \textbf{37} (2009), 1884--1900.

\bibitem{CHM}
L.~Caporaso, J.~Harris, and B.~Mazur,
\href{https://doi.org/10.1090/S0894-0347-97-00195-1}{\emph{Uniformity of rational points}},
J. Amer. Math. Soc. \textbf{10} (1997), 1--35.

\bibitem{CY}
C.-Y. Chi and S.-T. Yau, \emph{A new geometric approach to problems in birational geometry},
\href{https://arxiv.org/abs/0811.2965}{arXiv:0811.2965}.

\bibitem{DW}
M.~Davidson and T.~D. Wooley,
\emph{Bombieri--Lang, Hypothesis \(K^*\), and Waring's problem},
\href{https://hexagonmath.org/pdf/2612.01182v1}{Hexagon 2612.01182v1} (2026).

\bibitem{DWK}
M.~Davidson and T.~D. Wooley,
\emph{Bombieri--Lang, Hypothesis \(K^*\), and Waring's problem over number fields},
\href{https://hexagonmath.org/pdf/2612.01183v1}{Hexagon 2612.01183v1} (2026).

\bibitem{DK}
J.-P. Demailly and J.~Koll\'ar,
\href{https://arxiv.org/abs/math/9910118}{\emph{Semi-continuity of complex singularity exponents and K\"ahler--Einstein metrics on Fano orbifolds}},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{34} (2001), 525--556.

\bibitem{DZ}
Z.~Ding and M.~E. Zieve,
\href{https://arxiv.org/abs/2103.07921}{\emph{The relative Riemann--Hurwitz formula}},
Comm. Algebra \textbf{50} (2022), 5033--5041.

\bibitem{ER}
G.~Elekes and L.~R\'onyai,
\href{https://doi.org/10.1006/jcta.1999.2976}{\emph{A combinatorial problem on polynomials and rational functions}},
J. Combin. Theory Ser. A \textbf{89} (2000), 1--20.

\bibitem{Erdos}
P.~Erd\H{o}s, \emph{Some remarks on number theory},
Riveon Lematematika \textbf{9} (1955), 45--48 (in Hebrew, with English summary).

\bibitem{Ford}
K.~Ford, \href{https://arxiv.org/abs/math/0607473}{\emph{Integers with a divisor in \((y,2y]\)}},
in \emph{Anatomy of Integers}, CRM Proc. Lecture Notes \textbf{46} (2008), 65--80.

\bibitem{Fried}
M.~Fried, \href{https://doi.org/10.1215/ijm/1256052044}{\emph{The field of definition of function fields and a problem in the reducibility of polynomials in two variables}},
Illinois J. Math. \textbf{17} (1973), 128--146.

\bibitem{GGMT}
W.~T. Gowers, B.~Green, F.~Manners, and T.~Tao,
\href{https://arxiv.org/abs/2311.05762}{\emph{On a conjecture of Marton}},
Ann. of Math. (2) \textbf{201} (2025), 515--549.

\bibitem{Kol}
J.~Koll\'ar, \emph{Resolution of singularities---Seattle lecture},
\href{https://arxiv.org/abs/math/0508332}{arXiv:math/0508332}.

\bibitem{Lando}
S.~K. Lando,
\href{https://doi.org/10.1070/RM2002v057n03ABEH000511}{\emph{Ramified coverings of the two-dimensional sphere and the intersection theory in spaces of meromorphic functions on algebraic curves}},
Russian Math. Surveys \textbf{57} (2002), 463--533.

\bibitem{Liu}
J.~Liu, \emph{A counterexample to the near-quadratic Elekes--R\'onyai
expander conjecture over \(\mathbb R\)},
\href{https://arxiv.org/abs/2606.16738}{arXiv:2606.16738}.

\bibitem{MRSW}
M.~Makhul, O.~Roche-Newton, S.~Stevens, and A.~Warren,
\href{https://doi.org/10.1007/s11856-022-2291-9}{\emph{The Elekes--Szab\'o problem and the Uniformity Conjecture}},
Israel J. Math. \textbf{248} (2022), 39--66.
Numbering follows \href{https://arxiv.org/abs/2009.13258}{arXiv:2009.13258}.

\bibitem{MRWZ}
M.~Makhul, O.~Roche-Newton, A.~Warren, and F.~de~Zeeuw,
\emph{Constructions for the Elekes--Szab\'o and Elekes--R\'onyai problems},
\href{https://doi.org/10.37236/8668}{Electron. J. Combin. \textbf{27} (2020), P1.57}.

\bibitem{Pako}
F.~Pakovich,
\href{https://doi.org/10.1016/j.bulsci.2009.06.003}{\emph{Prime and composite Laurent polynomials}},
Bull. Sci. Math. \textbf{133} (2009), 693--732.

\bibitem{Poh}
C.~Pohoata, \emph{Split primes and the Elekes--R\'onyai problem},
\href{https://arxiv.org/abs/2606.13619}{arXiv:2606.13619}.

\bibitem{RSS}
O.~E. Raz, M.~Sharir, and J.~Solymosi,
\href{https://arxiv.org/abs/1401.7419}{\emph{Polynomials vanishing on grids: the Elekes--R\'onyai problem revisited}},
Amer. J. Math. \textbf{138} (2016), 1029--1065.

\bibitem{RSZ}
O.~E. Raz, M.~Sharir, and F.~de~Zeeuw,
\emph{Polynomials vanishing on Cartesian products: the Elekes--Szab\'o theorem revisited},
\href{https://doi.org/10.1215/00127094-3674103}{Duke Math. J. \textbf{165} (2016), 3517--3566}.
Numbering follows \href{https://arxiv.org/abs/1504.05012}{arXiv:1504.05012}.

\bibitem{Schur}
I.~Schur,
\href{https://doi.org/10.1515/crll.1911.140.1}{\emph{Bemerkungen zur Theorie der beschr\"ankten Bilinearformen mit unendlich vielen Ver\"anderlichen}},
J. Reine Angew. Math. \textbf{140} (1911), 1--28.

\bibitem{Sol}
J.~Solymosi, \emph{Expanding polynomials over the rationals},
\href{https://arxiv.org/abs/1212.3365}{arXiv:1212.3365}.

\bibitem{SZ}
J.~Solymosi and J.~Zahl,
\href{https://arxiv.org/abs/2211.13294}{\emph{Improved Elekes--Szab\'o type estimates using proximity}},
J. Combin. Theory Ser. A \textbf{201} (2024), 105813.

\bibitem{spread}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/054K}{Tag 054K} (Chevalley's theorem),
\href{https://stacks.math.columbia.edu/tag/01ZM}{Tag 01ZM} (limits of schemes of finite presentation)
and \href{https://stacks.math.columbia.edu/tag/03H2}{Tag 03H2} (Stein factorization).

\bibitem{Tak}
S.~Takayama, \emph{On the invariance and the lower semi-continuity
of plurigenera of algebraic varieties}, J. Algebraic Geom. \textbf{16}
(2007), 1--18. See also
\href{https://www.mathsoc.jp/section/algebra/algsymp_past/algsymp08_files/takayama.pdf}{the author's 2008 survey, Theorem~1.5(2)}.

\bibitem{TaoE}
T.~Tao,
\href{https://arxiv.org/abs/0906.4387}{\emph{Sumset and inverse sumset theorems for Shannon entropy}},
Combin. Probab. Comput. \textbf{19} (2010), 603--639.

\bibitem{esComp}
\emph{The exponent \(3/2\) in the Elekes--Szab\'o problem over the integers},
companion manuscript, December 2026.
\end{thebibliography}
\end{document}